\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OH}{\mathcal{O}_H}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fc}{\mathfrak{c}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\fr}{\mathfrak{r}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\Bc}{\mathcal{B}}

\newcommand{\Gal}{\mathrm{Gal}}

\newcommand{\Nm}{\mathrm{N}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Kab}{K^{\mathrm{ab}}}
\newcommand{\ve}{\varepsilon}
\newcommand{\ep}{\epsilon}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\br}[1]{\langle #1\rangle}

\begin{document}

\title[Square roots of Stark units over real quadratic fields]{Square roots of Stark units\\ over real quadratic fields}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 6, 2026}
\hypersetup{pdftitle={Square roots of Stark units over real quadratic fields},pdfauthor={Manvir Jaswal},pdfkeywords={Stark units, Stark's conjectures, real quadratic fields, finite quantum dilogarithms, Kummer theory}}

\begin{abstract}
Let $K$ be a real quadratic field, $\ff$ a nonzero proper ideal, $\infty_2$ a real place and $H$ the ray class field of modulus $\ff\infty_2$. Radchenko and Wheeler proved that the Stark numbers for $H/K$ are units of $H$ with the predicted Galois action. Using results of their preprint, we prove that the square roots of these units generate an abelian extension of $K$. So Stark's rank-one conjecture in Tate's form holds at the real places for every finite abelian extension of $K$. In the main case, products of values of Faddeev's modular quantum dilogarithm at points of level $\ff\fq$, for an auxiliary split prime $\fq$, are square roots in $H$ of ratios of Stark numbers. A symmetry between two such primes shows that Galois commutators fix the square roots.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $K\subset\R$ be a real quadratic field, $x\mapsto x'$ its nontrivial automorphism, $\infty_1$ the inclusion $K\subset\R$ and $\infty_2$ the embedding $x\mapsto x'$. Let $\ff\subsetneq\OK$ be a nonzero ideal, let $\Bc=\Cl_{\ff\infty_2}(K)$ be the ray class group of modulus $\ff\infty_2$ and $H=H_{\ff\infty_2}$ its ray class field, and write $\sigma_b\in\Gal(H/K)$ for the Artin symbol of $b\in\Bc$. Put $S=\{\infty_1,\infty_2\}\cup\{\fp\mid\ff\}$ and, for $b\in\Bc$,
\[
\zeta_S(s,b)=\sum_{\fa}\Nm\fa^{-s},
\]
the sum over the integral ideals $\fa$ prime to $\ff$ in the class $b$. The place $\infty_1$ splits completely in $H$. Let $r\in\Bc$ be the class of $(\alpha)$ for any $\alpha\equiv1\pmod{\ff}$ with $\alpha>0>\alpha'$; it generates the decomposition group of $\infty_2$ in $\Gal(H/K)$. The Stark numbers are
\begin{equation}\label{eq:stark-numbers}
\ep_b=\exp\bigl(\zeta_S'(0,b)-\zeta_S'(0,br)\bigr)>0\qquad(b\in\Bc).
\end{equation}
Since $H/K$ is Galois, all embeddings of $H$ into $\R$ that extend $\infty_1$ have the same image, and we regard $H$ as a subfield of $\R$ in this way.

In this setting Stark's rank-one conjecture \cite{Stark76,Stark80}, in the form Tate gave it \cite[Ch.~IV, \S2]{Tate84}, predicts a unit $u$ of $H$ with absolute value $1$ at every place above $\infty_2$, with $\log|\sigma_b(u)|=-2\zeta_S'(0,b)$ for every $b\in\Bc$, and with $H(\sqrt u)/K$ abelian (called Tate's refinement in \cite[\S9]{RW2}, \cite{Kopp25}, \cite{AFK25}). When $r\neq1$ we have $\zeta_S'(0,br)=-\zeta_S'(0,b)$ (\cref{lem:law}), so the first two requirements hold if the numbers $\ep_b$ are units of $H$, permuted by $\Gal(H/K)$ through the Artin map, with absolute value $1$ at the places above $\infty_2$. The third says that $H(\sqrt{\ep_b})/K$ is abelian.

By the formulas of Shintani \cite{Shintani78} and Yamamoto \cite{Yamamoto08} (see \cite[\S2.3]{RW1}), $\ep_b$ is expressed through values of Faddeev's modular quantum dilogarithm at real quadratic points. Kopp \cite[Theorem~1.1]{Kopp25} writes $\ep_b$ or $\ep_b^2$ as an explicit root of unity times the square of the inverse of such a value, a real multiplication value of his Shintani--Faddeev modular cocycle. Radchenko and Wheeler \cite{RW1} showed that these values are algebraic, by a finite system of polynomial equations that they satisfy and that has finitely many solutions. In \cite{RW2} Radchenko and Wheeler proved that each such value $E_{I,\ve}(x)$ is an algebraic unit and determined how $\Gal(\Qb/K)$ acts on the values. For the Stark numbers this gives the first two requirements \cite[Theorem~10]{RW2}: $\ep_b\in\OH^\times$, $\sigma_{b'}(\ep_b)=\ep_{bb'}$, every conjugate of $\ep_b$ over $\infty_1$ is positive and every conjugate over $\infty_2$ has absolute value $1$. The third requirement is left open there \cite[\S9]{RW2}. We prove it.

\begin{theorem}\label{thm:main}
Let $K\subset\R$ be a real quadratic field, $\ff\subsetneq\OK$ a nonzero ideal, and $\Bc$, $H$ and $\ep_b$ as above. Then $H(\sqrt{\ep_b})/K$ is abelian for every $b\in\Bc$.
\end{theorem}

The proof uses the definition of $E_{I,\ve}$ and the statements \eqref{E:pos}--\eqref{E:thm10} of \cite{RW2} recalled in \cref{sec:rw}; their proofs in \cite{RW2} use results of \cite{RW1}, and those that \cite{RW1} states without proof or proves only at the repelling fixed point are proved in \cref{app:rw1}.

\begin{corollary}\label{cor:stark}
Put $u=\ep_1^{-1}$, where $1\in\Bc$ is the trivial class. Then $u\in\OH^\times$, $|u|_{w'}=1$ for every place $w'$ of $H$ above $\infty_2$, $\log\sigma_b(u)=-2\zeta_S'(0,b)$ for every $b\in\Bc$, and $H(\sqrt u)/K$ is abelian. In particular Stark's rank-one conjecture in Tate's form, $\mathrm{St}(H/K,S,\infty_1)$ of \cref{conj:st}, holds.
\end{corollary}

\begin{corollary}\label{cor:general}
Let $F/K$ be a finite abelian extension and $v$ a real place of $K$ that splits completely in $F$. Then $\mathrm{St}(F/K,S',v)$ holds for every finite set $S'$ of places of $K$ containing the archimedean places and the primes ramified in $F$, with $|S'|\ge3$.
\end{corollary}

The conclusion of \cref{cor:stark} is \cite[Conjecture~6.9]{Kopp25}, restated as \cite[Conjecture~2.8]{AFK25}. When $[H:K]=2$ it is Tate's theorem for quadratic extensions \cite[Theorem~3.5 and Proposition~2.5]{Rubin96} (compare \cite[Ch.~IV, Theorem~5.4]{Tate84}), and when $\Gal(H/K)$ has exponent $2$ it is, under the conditions of \cite[Theorem~7.3.2]{Dasgupta99}, a theorem of Sands.

\subsection*{The case that needs a new argument}
Let $\ve=\ve_\ff>1$ generate the group of totally positive units congruent to $1$ modulo $\ff$, and let $t\in\{1,2\}$ be the order of the kernel of the map from the narrow ray class group $\Cl^+_K(\ff)$ onto $\Bc$. Then $t=1$ exactly when some unit $\nu\equiv1\pmod\ff$ has $\nu<0<\nu'$. By \cite[\S9]{RW2}, for an integral ideal $\fa$ prime to $\ff$ in the class $b$,
\[
\ep_b=\bigl|E_{\ff\fa^{-1},\ve}(1)\bigr|^{-t}.
\]
When $t=2$, the conjugation formula for $E$ writes $\ep_b$ as a root of unity times $E_{\ff\fa^{-1},\ve}(1)^{-2}$, and \cite[Corollary~1]{RW2} puts $E_{\ff\fa^{-1},\ve}(1)$ in an abelian extension of $K$; so $\sqrt{\ep_b}$ is abelian over $K$ at once (\cref{prop:t2}). When $t=1$ the value $E_{\ff\fa^{-1},\ve}(1)$ is positive and $\ep_b$ is its inverse. The reciprocity law of \cite{RW2} then concerns $\ep_b$ itself, and it determines the action of $\Gal(\Qb/K)$ on $\sqrt{\ep_b}$ only up to sign. This is the case treated in \cref{sec:odd}.

\subsection*{The idea}
Suppose $t=1$ and $r\neq1$, and let $\nu\equiv1\pmod\ff$ be a unit with $\nu<-1$, $\nu'>0$ and $\nu^2=\ve$. For a class $c\in\Bc$ let $I_c=\ff\fa_c^{-1}$ with $\fa_c$ an integral ideal in $c$ prime to $\ff$, so that $\ep_c=E_{I_c,\ve}(1)^{-1}$. Take a prime $\fq$ of $K$ of degree one over a prime $p\nmid 2\Nm\ff\,d_K$, at which $\nu$ is not a square, and write $c[\fq]$ for the product of $c$ and the class of $\fq$. Then the order $m$ of $\nu$ modulo $\fq$ is even, and $\eta=\nu^m$ is again a period of $I_c$, with $\sqrt\eta\in K$. Multiplication by $\nu$ permutes the nonzero elements of $\fq^{-1}I_c/I_c$ in $(p-1)/m$ orbits $O$. Choose $h_O\in O$ and put
\begin{equation}\label{eq:theta-intro}
\Theta_c=\prod_{O}E_{I_c,\eta}(1+h_O).
\end{equation}
Since $m$ is even, each $\nu$-orbit is the union of two orbits of $\ve=\nu^2$, and $\Theta_c$ takes one point from each pair. So $\Theta_c$ keeps half of the numerators $E_{I_c,\eta}(1+h)$ of the product over the $\ve$-orbits in the proof of \cite[Theorem~8]{RW2}, at $x=1$ and with the prime $\fr$ of \cite[Theorem~7]{RW2} equal to $\fq$. Three facts about $\Theta_c$ combine.
\begin{enumerate}
\item The homothety by $\nu$, which has signs $(-,+)$, makes the values of $E$ on the two $\ve$-orbits complex conjugates, and the factors of $\Theta_c$ are real. So the distribution relation of \cite{RW2} for $I_c\subset\fq^{-1}I_c$ gives $\Theta_c^2=\ep_c/\ep_{c[\fq]}$ (\cref{prop:theta-real}).
\item As $\sqrt\eta\in K$, the reciprocity law of \cite[Corollary~1]{RW2} at the period $\eta$ gives $\Theta_c\in H$ and $\sigma_b(\Theta_c)=\Theta_{cb}$ for $b\in\Bc$ (\cref{prop:theta-artin}).
\item For a second such prime $\fq_2$, over another rational prime, $\Theta^{(\fq)}_{c[\fq_2]}/\Theta^{(\fq)}_c=\Theta^{(\fq_2)}_{c[\fq]}/\Theta^{(\fq_2)}_c$, as both sides are products of the same values of $E$ at the level $\fq\fq_2$ (\cref{prop:symmetry}).
\end{enumerate}
By (a) and (b), $\sqrt{\ep_c}=\pm\Theta_c\sqrt{\ep_{c[\fq]}}$ with $\Theta_c\in H$. So if $g\in\Gal(\Qb/K)$ acts on $H$ as $\sigma_a$ and $g(\sqrt{\ep_c})=\kappa(g,c)\sqrt{\ep_{ca}}$, then $\kappa(g,c[\fq])$ is $\kappa(g,c)$ times the signs of $\Theta_c$ and $\Theta_{ca}$. Taking $\fq$ in the class of $c^{-1}$, (a) and (b) give $HL=H(\sqrt{\ep_1})$ for $L=K(\sqrt{\ep_c}:c\in\Bc)$ (\cref{cor:ratio}); so $\Gal(HL/K)$ is a central extension of $\Bc$ by a subgroup of $\{\pm1\}$, and it is abelian if and only if its commutator pairing on $\Bc$ vanishes. When $\Bc$ is cyclic, as in the example of \cref{sec:example}, this is automatic, and \cref{thm:t1} follows from \cref{cor:ratio} alone. In general, given $g$ and $g_1$ in $\Gal(\Qb/K)$, take $\fq$ and $\fq_2$ in the classes $a_1$ and $a$ with $g_1|_H=\sigma_{a_1}$ and $g|_H=\sigma_a$, as Chebotarev's theorem allows (\cref{lem:aux-classes}). Then (c) says exactly that $gg_1$ and $g_1g$ agree on every $\sqrt{\ep_c}$, which is the vanishing of the pairing, so $HL$ is abelian over $K$ (\cref{thm:t1}). Like a Gauss sum, $\Theta_c$ is a square root of a known number with a known Galois action.

\subsection*{When \texorpdfstring{$\ff$}{f} is prime to \texorpdfstring{$2$}{2}}
When moreover $t=1$, we can name the quadratic extension of $H$ that contains the square roots.

\begin{theorem}\label{thm:square}
Let $\ff$ be prime to $2$ with $t=1$, and let $\ve_0>1$ be the fundamental unit of $K$. Then $\Nm\ve_0=-1$, and exactly one of $\ep_b$ and $\ep_b\ve_0$ is a square in $H$, the same one for every $b\in\Bc$. Thus $\sqrt{\ep_b}\in H(\sqrt{\ve_0})$, the unique quadratic extension of $H$ inside $H_{4\ff\infty_2}$.
\end{theorem}

In every such case we computed, it is $\ep_b\ve_0$ that is a square (\cref{q:square}).

\subsection*{Computations}
The example and the survey behind the question in \cref{sec:square} were computed with PARI/GP \cite{PARI}. The polynomials whose roots are the $\ep_b$ and the $\Theta_c$, and which root belongs to which class, are recognized from numerical values: $L$-function values to at least $120$ digits for the $\ep_b$, and values of $E$ at $32$ digits, computed with mpmath \cite{mpmath}, for the $\Theta_c$. This recognition is numerical and not proved; everything after it is exact, in the number fields involved. The programs and their outputs are deposited at \cite{Record}.

\section{Stark's conjecture and Radchenko and Wheeler's values}\label{sec:prelim}

\subsection{Stark's conjecture}
Let $M/k$ be a finite abelian extension of number fields with group $G$, let $S$ be a finite set of places of $k$ containing the archimedean places and the places that ramify in $M$, with $|S|\ge3$, and let $v\in S$ split completely in $M$. Fix a place $w$ of $M$ above $v$, let $e$ be the number of roots of unity in $M$, and for $\sigma\in G$ let $\zeta_S(s,\sigma)$ be the sum of $\Nm\fa^{-s}$ over the integral ideals $\fa$ of $k$ prime to $S$ with Artin symbol $\sigma$.

\begin{conjecture}[{Stark; Tate \cite[Ch.~IV, \S2]{Tate84}; see \cite[Conj.~4.3.2]{Dasgupta99}}]\label{conj:st}
There is $u\in M^\times$ such that $|u|_{w'}=1$ for every place $w'$ of $M$ not above $v$, $\log|\sigma(u)|_w=-e\,\zeta_S'(0,\sigma)$ for every $\sigma\in G$, and $M(u^{1/e})/k$ is abelian.
\end{conjecture}

We write $\mathrm{St}(M/k,S,v)$ for this statement. We take $k=K$, $M=H$, $S=\{\infty_1,\infty_2\}\cup\{\fp\mid\ff\}$ (so $|S|\ge3$, as $\ff\neq\OK$), $v=\infty_1$ and $w$ the place given by $H\subset\R$. Then $e=2$, since $H$ has a real place, and $\zeta_S(s,\sigma_b)=\zeta_S(s,b)$.

\begin{lemma}\label{lem:law}
If $r\neq1$ then $\zeta_S'(0,b)+\zeta_S'(0,br)=0$ for every $b\in\Bc$, so that $\ep_b=\exp(2\zeta_S'(0,b))$. If $r=1$ then $\zeta_S'(0,b)=0$ and $\ep_b=1$ for every $b$.
\end{lemma}

\begin{proof}
For a character $\chi$ of $\Bc$ put $L_S(s,\chi)=\sum_b\chi(b)\zeta_S(s,b)$. By Tate's formula for the order of vanishing \cite[Ch.~I]{Tate84} (see \cite[Prop.~3.2.4]{Dasgupta99}), $L_S(s,\chi)$ vanishes at $s=0$ to order $|S|-1$ if $\chi=1$, and to order the number of $v\in S$ whose decomposition group lies in $\ker\chi$ otherwise. The decomposition group of $\infty_1$ in $\Gal(H/K)$ is trivial and that of $\infty_2$ is generated by $\sigma_r$. So if $\chi(r)=1$, then $L_S(s,\chi)$ vanishes to order at least $2$. Now
\[
\zeta_S(s,b)+\zeta_S(s,br)=\frac{2}{|\Bc|}\sum_{\chi(r)=1}\cj{\chi(b)}\,L_S(s,\chi),
\]
whose derivative at $0$ vanishes. If $r=1$, every $\chi$ has $\chi(r)=1$, and so $\zeta_S'(0,b)$, which is $|\Bc|^{-1}\sum_\chi\cj{\chi(b)}L_S'(0,\chi)$, is $0$.
\end{proof}

\subsection{The values of Radchenko and Wheeler}\label{sec:rw}
We use the formulation of \cite[\S3]{RW2}. A pseudolattice is a free abelian subgroup $I\subset K$ of rank two, and a period of $I$ is a totally positive unit $\ve>1$ with $\ve I=I$. Put $G_{I,\ve}=(\ve-1)^{-1}I/I\subset K/I$, a group of order $\mathrm{Tr}(\ve)-2$. Radchenko and Wheeler \cite[Definition~1]{RW2} define a function $E_{I,\ve}\colon G_{I,\ve}\to\C$ with $E_{I,\ve}(0)=\sqrt\ve$; for $x\neq0$, $E_{I,\ve}(x)$ is $\mu_{I,\ve}$ times the value of Faddeev's modular quantum dilogarithm $\Phi_{\gamma,u,0}$ of Garoufalidis, Kashaev and Zagier \cite[\S2.2]{RW1} at the argument $x/\beta_2$ and the attracting fixed point $\tau=\beta_1/\beta_2$ of the matrix $\gamma\in\mathrm{SL}_2(\Z)$ of multiplication by $\ve$, where $(\beta_1,\beta_2)$ is a basis of $I$ that is oriented, that is, $\beta_1\beta_2'-\beta_1'\beta_2>0$, and has $\beta_2$ totally positive, $(\ve^{-1}-1)x=u\beta_1+v\beta_2$, and $\mu_{I,\ve}=\mu_\gamma$ is the Dedekind eta multiplier, a $24$th root of unity \cite[Proposition~1]{RW2}. The value $E_{I,\ve}(x)$ does not depend on the representative of $x$ or on the oriented basis with $\beta_2$ totally positive \cite[\S3 and App.~B]{RW2}. Let $\omega_I$ be the alternating $\Q$-bilinear form on $K$ with $\omega_I(\beta_1,\beta_2)=1$ on oriented bases of $I$, and for $s\in I$ let $s_I(s)$ be $1$ if $s\in2I$ and $-1$ otherwise. For $x\in G_{I,\ve}$,
\begin{equation}\label{eq:gauss}
\br{x}=\br{x}_{I,\ve}=s_I\bigl((\ve-1)x\bigr)\,\exp\bigl(\pi i\,\omega_I(x,\ve x)\bigr)
\end{equation}
\cite[(2)]{RW2} is a root of unity, as $\omega_I$ takes rational values. Moreover $\br{-x}=\br x$, and $\br{x;y}=\br{x+y}/(\br x\br y)=\exp\bigl(2\pi i\,\omega_I(x-\ve x,y)\bigr)$ for $x,y\in G_{I,\ve}$ \cite[(3)]{RW2}. We use the following statements of \cite{RW2}, for any pseudolattice $I$ with period $\ve$; $\cj z$ is the complex conjugate of $z$.
\begin{enumerate}[label=(E\arabic*),ref=E\arabic*]
\item\label{E:pos} If $\alpha\in K$ is totally positive, then $E_{\alpha I,\ve}(\alpha x)=E_{I,\ve}(x)$ for $x\in G_{I,\ve}$ \cite[(1)]{RW2}.
\item\label{E:refl} $E_{I,\ve}(x)E_{I,\ve}(-x)=\br{x}^{-1}$ for $0\neq x\in G_{I,\ve}$ \cite[(4)]{RW2}.
\item\label{E:conj} $\cj{E_{I,\ve}(x)}=E_{I,\ve}(x)\br{x}$ for $x\in G_{I,\ve}$ \cite[(7)]{RW2}.
\item\label{E:dist} If $I\subset J$ are pseudolattices with period $\ve$, $d=|J/I|$ and $\pi\colon K/I\to K/J$ is the projection, then for $x\in G_{J,\ve}$
\[
\frac{\mu_{I,\ve}^d}{\mu_{J,\ve}}\,E_{J,\ve}(x)=\prod_yE_{I,\ve^{r_y}}(y),
\]
the product over representatives $y$ of the $\ve$-orbits in $\pi^{-1}(x)$, one per orbit, where $r_y\ge1$ is least with $\ve^{r_y}y=y$ \cite[Proposition~3(i)]{RW2}.
\item\label{E:homo} If $\alpha\in K^\times$ has $\alpha<0<\alpha'$, then $E_{\alpha I,\ve}(\alpha x)=E_{I,\ve}(-x)^{-1}$ for $0\neq x\in G_{I,\ve}$ \cite[Proposition~8]{RW2}.
\item\label{E:neg} If $\nu$ is a unit with $\nu I=I$, $\Nm\nu=-1$ and $|\nu|>1$, then $\mu_{I,\nu^2}=1$. If moreover $\nu<-1$ and $0\neq x\in K/I$ has $\nu x=x$, then $E_{I,\nu^{2k}}(x)>0$ for every $k\ge1$ \cite[Lemma~11]{RW2}.
\item\label{E:cor1} If $I$ is a fractional ideal of $\OK$ and $x\in G_{I,\ve}$ has additive order $d$, then $E_{I,\ve}(x)/E_{I,\ve}(0)$ lies in the narrow ray class field $H^+_d$ of $K$ of modulus $d\OK$. Moreover
\[
\sigma_\fc\bigl(E_{I,\ve}(x)/E_{I,\ve}(0)\bigr)=E_{\fc^{-1}I,\ve}(x)/E_{I,\ve}(0)
\]
for every integral ideal $\fc$ prime to $d$, where $\sigma_\fc$ is the Artin symbol of $\fc$ in $\Gal(H^+_d/K)$ \cite[Corollary~1]{RW2}.
\item\label{E:stark} For an integral ideal $\fa$ prime to $\ff$ in the class $b\in\Bc$, the class of $1$ in $K/\ff\fa^{-1}$ is a nonzero element of $G_{\ff\fa^{-1},\ve_\ff}$, and $\ep_b=|E_{\ff\fa^{-1},\ve_\ff}(1)|^{-t}$, with $\ve_\ff$ and $t$ as in \cref{sec:intro} \cite[\S9]{RW2}.
\item\label{E:thm10} $\ep_b\in\OH^\times$ and $\sigma_{b'}(\ep_b)=\ep_{bb'}$ for $b,b'\in\Bc$; every conjugate of $\ep_b$ extending $\infty_1$ is positive and every conjugate extending $\infty_2$ has absolute value $1$ \cite[Theorem~10]{RW2}.
\end{enumerate}
In \cite{RW2}, \eqref{E:cor1} is stated for every pseudolattice $I$, with the ray class field $H^+_{\mathcal O,d}$ of the multiplier ring $\mathcal O$ of $I$, which is $H^+_d$ when $\mathcal O=\OK$ \cite[\S8]{RW2}; Artin symbols there are arithmetic. Since $H\subset\R$, \eqref{E:thm10} says in particular that $\ep_b$, as a real number, is an element of $H$.

\section{Tate's form, and the case \texorpdfstring{$t=2$}{t = 2}}\label{sec:easy}

\begin{proof}[Proof of \cref{cor:stark}, given \cref{thm:main}]
If $r=1$, all $\ep_b$ equal $1$ and all $\zeta_S'(0,b)$ vanish (\cref{lem:law}), and $u=1$ has the stated properties. Let $r\neq1$. By \eqref{E:thm10}, $u=\ep_1^{-1}$ is a unit of $H$, $\sigma_b(u)=\ep_b^{-1}$, and $|u|_{w'}=1$ at the places $w'$ above $\infty_2$; and $\log\ep_b^{-1}=-2\zeta_S'(0,b)$ by \cref{lem:law}. Finally $H(\sqrt u)=H(\sqrt{\ep_1})$ is abelian over $K$ by \cref{thm:main}. As $u$ is a unit, $|u|_{w'}=1$ at every finite place, so $u$ satisfies \cref{conj:st} with $e=2$.
\end{proof}

\begin{proof}[Proof of \cref{cor:general}]
If both real places of $K$ split completely in $F$, the corollary is \cite[Prop.~4.3.4]{Dasgupta99}. Otherwise exactly one does; exchanging the two embeddings of $K$, we may take it to be $v=\infty_1$. Then $\infty_2$ ramifies in $F$, so $F$ has conductor $\fg\infty_2$, with $\fg$ its finite part, and $F\subset H_{\fg\infty_2}$. Here $\fg\neq\OK$: every principal ideal has a generator positive at $\infty_2$, so $H_{\infty_2}$ is the Hilbert class field, in which $\infty_2$ does not ramify. The primes dividing $\fg$ are those ramified in $F$, so $S'$ contains $S_\fg=\{\infty_1,\infty_2\}\cup\{\fp\mid\fg\}$. \Cref{cor:stark} for the modulus $\fg\infty_2$ gives $\mathrm{St}(H_{\fg\infty_2}/K,S_\fg,\infty_1)$. As $S_\fg$ contains the primes ramified in $H_{\fg\infty_2}$ and $\infty_1$ splits completely there, \cite[Prop.~4.3.8]{Dasgupta99} gives $\mathrm{St}(F/K,S_\fg,\infty_1)$, and \cite[Prop.~4.3.7]{Dasgupta99} gives $\mathrm{St}(F/K,S',\infty_1)$.
\end{proof}

\begin{proposition}\label{prop:t2}
If $t=2$, then $\sqrt{\ep_b}\in\Kab$ for every $b\in\Bc$, so $H(\sqrt{\ep_b})/K$ is abelian.
\end{proposition}

\begin{proof}
We argue as in the case $t=2$ of the proof of \cite[Theorem~10]{RW2}. Let $\fa$ be an integral ideal prime to $\ff$ in $b$, $I=\ff\fa^{-1}$, $\ve=\ve_\ff$ and $E=E_{I,\ve}(1)$. By \eqref{E:stark} and \eqref{E:conj}, $\ep_b=(E\cj E)^{-1}=\br{1}^{-1}E^{-2}$. Let $\zeta$ be a root of unity with $\zeta^2=\br1^{-1}$. Then $\sqrt{\ep_b}=\pm\zeta E^{-1}$. Here $E=(E/\sqrt\ve)\cdot\sqrt\ve$, where $E/\sqrt\ve=E/E_{I,\ve}(0)$ lies in $\Kab$ by \eqref{E:cor1} and $K(\sqrt\ve)/K$ has degree at most $2$. So $\sqrt{\ep_b}\in\Kab$, and $H(\sqrt{\ep_b})$, the compositum of $H$ and $K(\sqrt{\ep_b})$, is abelian over $K$.
\end{proof}

\section{The case \texorpdfstring{$t=1$}{t = 1}}\label{sec:odd}

Throughout this section $t=1$ and $r\neq1$; we write $\ve=\ve_\ff$, and $f$ for the least positive integer in $\ff$. For $c\in\Bc$ and an integral ideal $\fb$ prime to $\ff$, $c[\fb]$ is the product of $c$ and the class of $\fb$ in $\Bc$.

\subsection{Setting}

\begin{lemma}\label{lem:setting}
\begin{enumerate}
\item There is a unit $\nu\equiv1\pmod\ff$ with $\nu^2=\ve$, $\nu<-1$ and $\nu'>0$; in particular $\Nm\nu=-1$.
\item For every fractional ideal $I$ of $\OK$, $\mu_{I,\ve}=1$, and $E_{I,\ve^k}(x)>0$ for $k\ge1$ and every $0\neq x\in K/I$ with $\nu x=x$.
\item If $\fa$ is an integral ideal prime to $\ff$ in the class $b$, then $E_{\ff\fa^{-1},\ve}(1)=\ep_b^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $t=1$ there is a unit $\nu_1\equiv1\pmod\ff$ with $\nu_1<0<\nu_1'$. Then $\nu_1^2=\ve^j$ for some $j\in\Z$, and $j$ is odd, since otherwise $\nu_1=\pm\ve^{j/2}$ would have the same sign at both places. The unit $\nu=\nu_1\ve^{-(j-1)/2}$ has $\nu^2=\ve$, $\nu\equiv1\pmod\ff$ and the signs of $\nu_1$, and $|\nu|=\sqrt\ve>1$.
(b) Every fractional ideal is stable under the unit $\nu$, so this is \eqref{E:neg}.
(c) The class of $1$ in $K/\ff\fa^{-1}$ is nonzero by \eqref{E:stark} and fixed by $\nu$, as $\nu-1\in\ff\subset\ff\fa^{-1}$. By (b), $E_{\ff\fa^{-1},\ve}(1)>0$, and \eqref{E:stark} with $t=1$ gives the claim.
\end{proof}

Parts (a) and (c) are the case $t=1$ of the proof of \cite[Theorem~10]{RW2}. We fix $\nu$ as in (a). An admissible ideal for $c\in\Bc$ is an integral ideal $\fa$ prime to $\ff$ in the class $c$; then $\ff\subset\ff\fa^{-1}$, so $\nu-1$ and $\ve-1$ lie in $\ff\fa^{-1}$.

\begin{definition}\label{def:aux}
An auxiliary prime is a prime $\fq$ of $K$ of degree one over a rational prime $p\nmid2\,\Nm\ff\,d_K$, where $d_K$ is the discriminant of $K$, such that $\nu$ is not a square modulo $\fq$ (so the order of $\nu$ modulo $\fq$ is even).
\end{definition}

Let $\fq$ be an auxiliary prime (so $p\nmid f$), $\fq'$ its conjugate, so $p\OK=\fq\fq'$ with $\fq\neq\fq'$, and let $m=m(\fq)$ be the order of $\nu$ in $(\OK/\fq)^\times\cong\F_p^\times$. If $m$ were odd, $\nu\equiv(\nu^{(m+1)/2})^2$ would be a square modulo $\fq$; so $m$ is even. Put $\eta=\eta(\fq)=\nu^m$.

\begin{lemma}\label{lem:periods}
Let $\fq_1,\dots,\fq_N$ be auxiliary primes over distinct rational primes $p_1,\dots,p_N$, of orders $m_1,\dots,m_N$, and let $n$ be a positive common multiple of $m_1,\dots,m_N$. Then $\nu^n=\ve^{n/2}$ is a period of every fractional ideal, and $\nu^n-1\in\ff p_1\cdots p_N$.
\end{lemma}

\begin{proof}
As $n$ is even, $\nu^n=\ve^{n/2}$ is a totally positive unit greater than $1$. It is congruent to $1$ modulo $\ff$, as $\nu$ is, and modulo each $\fq_i$, as $m_i\mid n$. An element $x\in\OK$ is congruent to $a\in\Z$ modulo $\fq_i'$ if and only if $x'\equiv a\pmod{\fq_i}$, and $(\nu^n)'=(-\nu^{-1})^n=\nu^{-n}\equiv1\pmod{\fq_i}$; so $\nu^n\equiv1\pmod{\fq_i'}$. The ideals $\ff,\fq_1,\fq_1',\dots,\fq_N,\fq_N'$ are pairwise coprime, since $p_i\nmid\Nm\ff$, the $p_i$ are distinct and $\fq_i\neq\fq_i'$. So $\nu^n-1$ lies in their product $\ff p_1\cdots p_N$.
\end{proof}

\begin{lemma}\label{lem:ideals}
Let $\fa$ be an integral ideal prime to $\ff$ and $I=\ff\fa^{-1}$.
\begin{enumerate}
\item If $\fb$ is an integral ideal prime to $\ff$, then $1\notin\fb^{-1}I$. The class of $1$ in $K/I$ has additive order $f$.
\item Let $\fq$ be a prime of $K$ of norm a prime $p\nmid f$. Then $\fq^{-1}I/I$ is a vector space of dimension one over $\OK/\fq=\F_p$, on which a unit acts through its residue modulo $\fq$, and for $h\in\fq^{-1}I\smallsetminus I$ the class of $1+h$ in $K/I$ has additive order $fp$.
\item If moreover $\fc$ is an integral ideal prime to $\fq$, the inclusion $\fq^{-1}I\subset\fq^{-1}\fc^{-1}I$ induces an isomorphism from $\fq^{-1}I/I$ onto $\fq^{-1}\fc^{-1}I/\fc^{-1}I$ that commutes with multiplication by units.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $1\in\fb^{-1}\ff\fa^{-1}$, then $\ff$ divides $\fa\fb$, which is prime to $\ff\neq\OK$. For $a\in\Z$, $a\in I$ means that $\ff$ divides $a\fa$, that is, $a\in\ff$; so $1$ has order $f$.
(b) The group $\fq^{-1}I/I$ has order $\Nm\fq=p$ and is killed by $\fq$, so a unit acts on it as any integer congruent to it modulo $\fq$. A nonzero class $h$ has order $p$, which is prime to the order $f$ of $1$; so $1+h$ has order $fp$.
(c) Both groups have order $p$, and the kernel of the map is $(\fq^{-1}I\cap\fc^{-1}I)/I$. Comparing valuations, $\fq^{-1}I\cap\fc^{-1}I=(\fq^{-1}\cap\fc^{-1})I=I$, as $\fq\nmid\fc$.
\end{proof}

Fix an auxiliary prime $\fq$ over $p$, of order $m$, with $\eta=\nu^m$. Let $c\in\Bc$, let $\fa$ be admissible for $c$ and $I=\ff\fa^{-1}$. By \cref{lem:ideals}(b), $\nu$ permutes the $p-1$ nonzero elements of $\fq^{-1}I/I$ in $(p-1)/m$ orbits $O$ of length $m$, and $\ve=\nu^2$ permutes them in $2(p-1)/m$ orbits of length $m/2$. Choose a representative $h_O\in\fq^{-1}I$ of each $\nu$-orbit $O$ and define
\begin{equation}\label{eq:theta}
\Theta_c=\Theta^{(\fq)}_c=\prod_OE_{I,\eta}(1+h_O).
\end{equation}
The class of $1+h_O$ in $K/I$ lies in $G_{I,\eta}$, because $\eta-1\in\ff p$ by \cref{lem:periods}, while $\ff p\subset I$ and $p\fq^{-1}I=\fq'I\subset I$; and it is nonzero by \cref{lem:ideals}(a) with $\fb=\fq$. By \cref{prop:theta-real} below, $\Theta_c$ does not depend on the choice of $\fa$ or of the $h_O$.

\subsection{Reality}

\begin{lemma}\label{lem:homothety}
Let $I$ be a fractional ideal of $\OK$, $k\ge1$, and $0\neq y\in G_{I,\nu^{2k}}$. Then $E_{I,\nu^{2k}}(\nu y)=\cj{E_{I,\nu^{2k}}(y)}$.
\end{lemma}

\begin{proof}
Write $E=E_{I,\nu^{2k}}$. As $\nu I=I$ and $\nu<0<\nu'$, \eqref{E:homo} with $\alpha=\nu$ gives $E(\nu y)=E(-y)^{-1}$, which is $\br yE(y)$ by \eqref{E:refl} and $\cj{E(y)}$ by \eqref{E:conj}.
\end{proof}

When $\nu y=y$ this is the reality of $E_{I,\nu^2}(y)$ observed in \cite[App.~B.1]{RW2}.

\begin{lemma}\label{lem:phases}
Let $\fq_1,\dots,\fq_N$ and $n$ be as in \cref{lem:periods}, and $\fb=\fq_1\cdots\fq_N$. Let $\fa$ be an integral ideal prime to $\ff$, $I=\ff\fa^{-1}$, $E=E_{I,\nu^n}$ and $\br\cdot=\br\cdot_{I,\nu^n}$.
\begin{enumerate}
\item The classes of $1$ and of every $h\in\fb^{-1}I$ lie in $G_{I,\nu^n}$, and $\br h=\br{1+h}=1$.
\item If $h\in\fb^{-1}I$, then $E(1+h)$ is real and nonzero, and $E(1+\nu h)=E(1+h)$. If moreover $h\notin I$, then $E(h)$ is real and nonzero, and $E(\nu h)=E(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\fb'=\fq_1'\cdots\fq_N'$, so that $\fb\fb'=p_1\cdots p_N\OK$. By \cref{lem:periods}, $\nu^n-1\in\ff\fb\fb'\subset\fb'I$ and $(\nu^n-1)\fb^{-1}I\subset\ff\fb'I\subset\fb'I$; as $\fb'I\subset I$, the first assertion follows. Next, $\omega_I(x,y)\in\Z$ for $x\in\fb'I$ and $y\in\fb^{-1}I$. Indeed, for an oriented basis $(\beta_1,\beta_2)$ of $I$,
\[
\omega_I(x,y)=(xy'-x'y)/(\beta_1\beta_2'-\beta_1'\beta_2),
\]
as both sides are alternating, $\Q$-bilinear and equal to $1$ at $(\beta_1,\beta_2)$. Here the denominator is $\Nm(I)\sqrt{d_K}$, while $xy'\in\fb'I\cdot\fb'^{-1}I'=\Nm(I)\OK$, so $xy'-x'y\in\Nm(I)\sqrt{d_K}\,\Z$. Now $x-\nu^nx\in\fb'I$ for $x\in\{1\}\cup\fb^{-1}I$, so the bicharacter $\br{x;y}=\exp(2\pi i\,\omega_I(x-\nu^nx,y))$ of \cite[(3)]{RW2} is $1$ for such $x$ and $y\in\fb^{-1}I$. Hence $h\mapsto\br h$ is a homomorphism from $\fb^{-1}I/I$ to $\C^\times$, and $\br{1+h}=\br1\br h$. The square of this homomorphism is trivial, as $\br{-h}=\br h$ and $\br0=1$, and $\fb^{-1}I/I$ has odd order $p_1\cdots p_N$; so $\br h=1$. Finally, the class of $1$ is nonzero by \eqref{E:stark} and fixed by $\nu$, so $E(1)>0$ by \cref{lem:setting}(b), $\nu^n$ being a power of $\ve$; and then $\br1=1$ by \eqref{E:conj}.
(b) The class $x$ of $1+h$, or of $h$ if $h\notin I$, is nonzero in $K/I$, by \cref{lem:ideals}(a) in the first case, and $\br x=1$ by (a). So $\cj{E(x)}=E(x)$ by \eqref{E:conj}, and $E(x)\neq0$ by \eqref{E:refl}. As $\nu-1\in\ff\subset I$, $\nu(1+h)\equiv1+\nu h\pmod I$, and \cref{lem:homothety} gives $E(1+\nu h)=\cj{E(1+h)}=E(1+h)$ and $E(\nu h)=\cj{E(h)}=E(h)$.
\end{proof}

\begin{proposition}\label{prop:theta-real}
Let $\fq$ be an auxiliary prime and $c\in\Bc$. Then $\Theta_c$ is a real number that does not depend on the choice of the admissible ideal $\fa$ or of the representatives $h_O$, and $\Theta_c^2=\ep_c/\ep_{c[\fq]}$.
\end{proposition}

\begin{proof}
Let $I=\ff\fa^{-1}$. Each factor $E_{I,\eta}(1+h_O)$ of $\Theta_c$ is real by \cref{lem:phases}(b) with $N=1$ and $n=m$, and by the same lemma it does not change when $h_O$ is replaced by another element $\nu^jh_O$ of $O$. Let $\fa_1$ be another admissible ideal for $c$ and $I_1=\ff\fa_1^{-1}$. Then $\fa_1=\lambda\fa$ with $\lambda'>0$ and $v_\fp(\lambda-1)\ge v_\fp(\ff)$ at the primes $\fp\mid\ff$, and replacing $\lambda$ by $\nu\lambda$ if necessary we may take $\lambda$ totally positive. So $I_1=\lambda^{-1}I$, and \eqref{E:pos} gives $E_{I_1,\eta}(\lambda^{-1}x)=E_{I,\eta}(x)$ for $x\in G_{I,\eta}$. Moreover $1-\lambda\in I$: it lies in $\fa^{-1}$, as $\lambda\in\fa_1\fa^{-1}\subset\fa^{-1}$, and $v_\fp(1-\lambda)\ge v_\fp(\ff)=v_\fp(\ff\fa^{-1})$ at the primes $\fp\mid\ff$. Hence $\lambda^{-1}(1+h)\equiv1+\lambda^{-1}h\pmod{I_1}$. The map $h\mapsto\lambda^{-1}h$ sends $\fq^{-1}I/I$ onto $\fq^{-1}I_1/I_1$ and $\nu$-orbits to $\nu$-orbits, so $\Theta_c$ formed with $\fa$ and the $h_O$ equals $\Theta_c$ formed with $\fa_1$ and the $\lambda^{-1}h_O$.

For the square, let $J=\fq^{-1}I$, and apply \eqref{E:dist} to $I\subset J$ with period $\ve$, $d=p$ and $x=1$, which lies in $G_{J,\ve}$ since $\ve-1\in\ff\subset J$. The factor $\mu_{I,\ve}^p/\mu_{J,\ve}$ is $1$ by \cref{lem:setting}(b). The fiber $\pi^{-1}(1)$ is $\{1+h:h\in J/I\}$, and because $\nu-1$ and $\ve-1$ lie in $\ff\subset I$, multiplication by $\nu$ and $\ve$ acts on it by $1+h\mapsto1+\nu h$ and $1+h\mapsto1+\ve h$. The point $1$ is an orbit with $r_y=1$. A nonzero $\nu$-orbit $O$ is the union of the $\ve$-orbits of $h_O$ and $\nu h_O$, each of length $m/2$, so each has $r_y=m/2$ and $\ve^{r_y}=\eta$; as representatives take $1+h_O$ and $\nu(1+h_O)\equiv1+\nu h_O$. Hence, by \cref{lem:homothety} and the reality of $E_{I,\eta}(1+h_O)$,
\[
E_{J,\ve}(1)=E_{I,\ve}(1)\prod_OE_{I,\eta}(1+h_O)\,E_{I,\eta}\bigl(\nu(1+h_O)\bigr)=E_{I,\ve}(1)\,\Theta_c^2.
\]
Now $J=\ff(\fa\fq)^{-1}$ with $\fa\fq$ admissible for $c[\fq]$, so \cref{lem:setting}(c) gives $E_{J,\ve}(1)=\ep_{c[\fq]}^{-1}$ and $E_{I,\ve}(1)=\ep_c^{-1}$.
\end{proof}

\subsection{The Artin law}

\begin{proposition}\label{prop:theta-artin}
Let $\fq$ be an auxiliary prime. Then $\Theta_c\in\OH^\times$ and $\sigma_b(\Theta_c)=\Theta_{cb}$ for all $b,c\in\Bc$.
\end{proposition}

\begin{proof}
Let $\fa$ be admissible for $c$, $I=\ff\fa^{-1}$ and $x=1+h_O$. By \cref{lem:ideals}(b), $x$ has additive order $fp$ in $K/I$, and $I$ is a fractional ideal of $\OK$. So \eqref{E:cor1} with period $\eta$ gives $E_{I,\eta}(x)/\sqrt\eta\in H^+_{fp}$ and $\sigma_\fc(E_{I,\eta}(x)/\sqrt\eta)=E_{\fc^{-1}I,\eta}(x)/\sqrt\eta$ for every integral ideal $\fc$ prime to $fp$. Here $\sqrt\eta=|\nu^{m/2}|=\pm\nu^{m/2}$ lies in $K$, as $m$ is even; so $E_{I,\eta}(x)\in H^+_{fp}$ and $\sigma_\fc(E_{I,\eta}(x))=E_{\fc^{-1}I,\eta}(x)$. Now $\fc^{-1}I=\ff(\fa\fc)^{-1}$ with $\fa\fc$ admissible for $c[\fc]$, and by \cref{lem:ideals}(c) the $h_O$ represent the $\nu$-orbits on the nonzero elements of $\fq^{-1}\fc^{-1}I/\fc^{-1}I$. So, by \cref{prop:theta-real},
\[
\sigma_\fc(\Theta_c)=\prod_OE_{\fc^{-1}I,\eta}(1+h_O)=\Theta_{c[\fc]}.
\]
As $\ff\mid fp\OK$, $H\subset H^+_{fp}$. Every element of $\Gal(H^+_{fp}/K)$ is $\sigma_\fc$ for some integral ideal $\fc$ prime to $fp$, and its restriction to $H$ is $\sigma_b$ with $b$ the class of $\fc$ in $\Bc$. So the elements of $\Gal(H^+_{fp}/H)$ are the $\sigma_\fc$ with $\fc$ in the trivial class of $\Bc$, and they fix $\Theta_c$. Hence $\Theta_c\in H$, and $\sigma_b(\Theta_c)=\Theta_{cb}$, taking $\fc$ in $b$. Finally, $\Theta_c^2=\ep_c/\ep_{c[\fq]}$ is a unit of $H$ by \eqref{E:thm10}, so $\Theta_c\in\OH^\times$.
\end{proof}

So the $|\Bc|$ numbers $\Theta_c$, counted with multiplicity, are the conjugates of $\Theta_1$ over $K$, and $\prod_{c\in\Bc}(X-\Theta_c)$, the characteristic polynomial of $\Theta_1$ for $H/K$, lies in $\OK[X]$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:aux-classes}
For every $a\in\Bc$ and every finite set $T$ of rational primes there is an auxiliary prime in the class $a$ over a rational prime not in $T$.
\end{lemma}

\begin{proof}
The places of $H$ above $\infty_1$ are real, while $K(\sqrt\nu)$ is complex above $\infty_1$, as $\nu<0$. So $K(\sqrt\nu)\not\subset H$, and $\Gal(H(\sqrt\nu)/K)=\Gal(H/K)\times\Gal(K(\sqrt\nu)/K)$. By Chebotarev's theorem the primes of $K$ whose Frobenius in this group is $\sigma_a$ times the nontrivial element have positive density. The primes of degree two have density $0$, so infinitely many of them have degree one, and all but finitely many of these lie over primes $p\notin T$ with $p\nmid2\,\Nm\ff\,d_K$. Such a prime $\fq$ is unramified in $K(\sqrt\nu)$, and $\nu$ is not a square modulo $\fq$, as its Frobenius moves $\sqrt\nu$; and its class in $\Bc$ is $a$.
\end{proof}

\begin{corollary}\label{cor:ratio}
For every $b\in\Bc$, $\ep_b/\ep_1\in(\OH^\times)^2$; so $H(\sqrt{\ep_b})=H(\sqrt{\ep_1})$.
\end{corollary}

\begin{proof}
Take an auxiliary prime $\fq$ in the class $b^{-1}$ (\cref{lem:aux-classes}). Then $b[\fq]=1$, and $\ep_b/\ep_1=(\Theta^{(\fq)}_b)^2$ with $\Theta^{(\fq)}_b\in\OH^\times$, by \cref{prop:theta-real,prop:theta-artin}.
\end{proof}

\subsection{The symmetry}

\begin{lemma}\label{lem:mu}
Let $\fq$ and $\fq_2$ be auxiliary primes over distinct rational primes $p$ and $p_2$, of orders $m$ and $m_2$; put $\eta=\nu^m$, $\ell=\gcd(m,m_2)$ and $n=\mathrm{lcm}(m,m_2)$. Let $\fa$ be an integral ideal prime to $\ff$, $I=\ff\fa^{-1}$ and $J=\fq_2^{-1}I$. Then for every $h\in\fq^{-1}I$,
\[
E_{J,\eta}(1+h)=E_{I,\eta}(1+h)\prod_{h_2}E_{I,\nu^n}(1+h+h_2),
\]
the product over representatives $h_2\in\fq_2^{-1}I$ of the orbits of $\eta$ on the nonzero elements of $\fq_2^{-1}I/I$.
\end{lemma}

\begin{proof}
The lattice $J$ has period $\eta$, and $|J/I|=p_2$. Let $x$ be $1+h$ or $0$. As for \eqref{eq:theta}, $x\in G_{I,\eta}$ by \cref{lem:periods}; so the image of $x$ in $K/J$ lies in $G_{J,\eta}$, and $\eta(x+h_2)\equiv x+\eta h_2\pmod I$ for $h_2\in J$. The fiber of $K/I\to K/J$ over $x$ is $\{x+h_2:h_2\in J/I\}$, and $\eta$ acts on $J/I$ through its residue modulo $\fq_2$ (\cref{lem:ideals}(b)), which has order $m_2/\ell$. So $h_2=0$ gives an orbit with $r_y=1$, and every other orbit has $r_y=m_2/\ell$ and $\eta^{r_y}=\nu^{mm_2/\ell}=\nu^n$. By \eqref{E:dist} for $I\subset J$ with period $\eta$ and $d=p_2$,
\[
\lambda\,E_{J,\eta}(x)=E_{I,\eta}(x)\prod_{h_2}E_{I,\nu^n}(x+h_2),\qquad\lambda=\frac{\mu_{I,\eta}^{p_2}}{\mu_{J,\eta}}.
\]
It remains to show that $\lambda=1$. At $x=0$, $E_{J,\eta}(0)=E_{I,\eta}(0)=\sqrt\eta$, so $\lambda=\prod_{h_2}E_{I,\nu^n}(h_2)$. By \cref{lem:phases}(b), for the prime $\fq_2$ and the multiple $n$ of $m_2$, each factor is real and nonzero, and $E_{I,\nu^n}(\nu h_2)=E_{I,\nu^n}(h_2)$. The $\nu$-orbit of $h_2$, of length $m_2$, is the union of the $\ell$ orbits of $\eta$ through $h_2,\nu h_2,\dots,\nu^{\ell-1}h_2$; so $\lambda$ is a product of $\ell$th powers of nonzero real numbers. As $m$ and $m_2$ are even, so is $\ell$, and $\lambda>0$. As $\mu_{I,\eta}$ and $\mu_{J,\eta}$ are $24$th roots of unity \cite[Proposition~1]{RW2}, $\lambda=1$.
\end{proof}

\begin{proposition}\label{prop:symmetry}
Let $\fq$ and $\fq_2$ be auxiliary primes over distinct rational primes. Then for every $c\in\Bc$,
\[
\frac{\Theta^{(\fq)}_{c[\fq_2]}}{\Theta^{(\fq)}_c}=\frac{\Theta^{(\fq_2)}_{c[\fq]}}{\Theta^{(\fq_2)}_c}.
\]
\end{proposition}

\begin{proof}
Keep the notation of \cref{lem:mu}, with $\fa$ admissible for $c$. Let $\mathcal P$ be the set of pairs $(h,h_2)$ of a nonzero element $h$ of $\fq^{-1}I/I$ and a nonzero element $h_2$ of $\fq_2^{-1}I/I$, and put $\psi(h,h_2)=E_{I,\nu^n}(1+h+h_2)$. This is well defined, as $1+h+h_2\in G_{I,\nu^n}$ by \cref{lem:phases}(a) with $\fb=\fq\fq_2$; and by \cref{lem:phases}(b), $\psi$ is real and $\psi(\nu h,\nu h_2)=\psi(h,h_2)$.

The ideal $\fa\fq_2$ is admissible for $c[\fq_2]$, with $\ff(\fa\fq_2)^{-1}=J$, and by \cref{lem:ideals}(c) the $h_O$ represent the $\nu$-orbits on the nonzero elements of $\fq^{-1}J/J$. So, by \cref{prop:theta-real} and \cref{lem:mu} with $h=h_O$,
\[
\Theta^{(\fq)}_{c[\fq_2]}=\prod_OE_{J,\eta}(1+h_O)=\Theta^{(\fq)}_c\prod_{(h_O,h_2)}\psi(h_O,h_2),
\]
with $h_2$ as in \cref{lem:mu}. The pairs $(h_O,h_2)$ represent the orbits of $\nu$ acting diagonally on $\mathcal P$. Indeed, there are $\frac{p-1}m\cdot\frac{\ell(p_2-1)}{m_2}=\frac{(p-1)(p_2-1)}n$ pairs. A power $\nu^j$ fixes a point of $\mathcal P$ if and only if $m\mid j$ and $m_2\mid j$, so every orbit has $n$ elements, and there are as many orbits as pairs. If $\nu^j(h_O,h_2)=(h_{O_1},h_2')$, then $O=O_1$, so $m\mid j$, and $h_2'=\eta^{j/m}h_2$ is in the $\eta$-orbit of $h_2$, so $h_2'=h_2$. In the same way, with the roles of $\fq$ and $\fq_2$ exchanged, $\Theta^{(\fq_2)}_{c[\fq]}/\Theta^{(\fq_2)}_c$ is the product of $\psi$ over another set of representatives of the same orbits, since $\mathrm{lcm}(m_2,m)=n$ and $\psi(h,h_2)$ depends only on $h+h_2$. As $\psi$ is constant on the orbits and $\Theta^{(\fq)}_c\neq0$, the two sides are equal.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}

\begin{theorem}\label{thm:t1}
Let $t=1$ and $r\neq1$, and let $L=K(\sqrt{\ep_c}:c\in\Bc)$, with positive square roots. Then $HL/K$ is abelian; so $H(\sqrt{\ep_b})/K$ is abelian for every $b\in\Bc$.
\end{theorem}

The proof below is the case $e=2$ of the implication (d)$\Rightarrow$(a) of \cite[Prop.~6.2.3]{Dasgupta99} (\cite[Ch.~IV, \S1]{Tate84}), with $\alpha_{\sigma_a}=\Theta^{(\fq_a)}_a$ for auxiliary primes $\fq_a$ in the classes $a^{-1}$ over distinct rational primes: \cref{prop:theta-real} gives $\sigma_a(\ep_1)/\ep_1=\ep_a/\ep_1=\alpha_{\sigma_a}^2$, and \cref{prop:symmetry} at $c=aa'$ is the cocycle condition $\sigma_{a'}(\alpha_{\sigma_a})/\alpha_{\sigma_a}=\sigma_a(\alpha_{\sigma_{a'}})/\alpha_{\sigma_{a'}}$ (\cref{prop:theta-artin}).

\begin{proof}
Fix an embedding $\Qb\subset\C$ that extends $H\subset\R$. For $g\in\Gal(\Qb/K)$ let $a\in\Bc$ be the class with $g|_H=\sigma_a$. By \eqref{E:thm10}, $g(\ep_c)=\ep_{ca}$, so $g(\sqrt{\ep_c})=\kappa(g,c)\sqrt{\ep_{ca}}$ with $\kappa(g,c)\in\{\pm1\}$. For an auxiliary prime $\fq$ let $s_\fq(c)\in\{\pm1\}$ be the sign of the real number $\Theta^{(\fq)}_c$. By \cref{prop:theta-real}, $\sqrt{\ep_c}=s_\fq(c)\,\Theta^{(\fq)}_c\sqrt{\ep_{c[\fq]}}$. Apply $g$, which acts on $\Theta^{(\fq)}_c$ as $\sigma_a$ (\cref{prop:theta-artin}):
\[
\kappa(g,c)\sqrt{\ep_{ca}}=s_\fq(c)\,\Theta^{(\fq)}_{ca}\,\kappa(g,c[\fq])\sqrt{\ep_{ca[\fq]}}=s_\fq(c)\,s_\fq(ca)\,\kappa(g,c[\fq])\sqrt{\ep_{ca}}.
\]
Hence
\begin{equation}\label{eq:transport}
\kappa(g,c[\fq])=s_\fq(c)\,s_\fq(ca)\,\kappa(g,c).
\end{equation}
Now let $g,g_1\in\Gal(\Qb/K)$ with $g|_H=\sigma_a$ and $g_1|_H=\sigma_{a_1}$. By \cref{lem:aux-classes} there are auxiliary primes $\fq$ in the class $a_1$ and $\fq_2$ in the class $a$ over distinct rational primes. For $c\in\Bc$,
\[
gg_1(\sqrt{\ep_c})=\kappa(g_1,c)\,\kappa(g,ca_1)\sqrt{\ep_{caa_1}},\qquad g_1g(\sqrt{\ep_c})=\kappa(g,c)\,\kappa(g_1,ca)\sqrt{\ep_{caa_1}}.
\]
By \eqref{eq:transport},
\begin{align*}
\kappa(g,ca_1)&=\kappa(g,c[\fq])=s_\fq(c)s_\fq(ca)\kappa(g,c),\\
\kappa(g_1,ca)&=\kappa(g_1,c[\fq_2])=s_{\fq_2}(c)s_{\fq_2}(ca_1)\kappa(g_1,c).
\end{align*} So $gg_1$ and $g_1g$ agree on $\sqrt{\ep_c}$ if and only if $s_\fq(c)s_\fq(c[\fq_2])=s_{\fq_2}(c)s_{\fq_2}(c[\fq])$, that is, if and only if the two sides of \cref{prop:symmetry} have the same sign, which they do. They agree on $H$, as $H/K$ is abelian. So the commutator of any two elements of $\Gal(\Qb/K)$ is trivial on $HL$, and $HL/K$ is abelian. Finally $H(\sqrt{\ep_b})\subset HL$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
If $r=1$, all $\ep_b=1$ (\cref{lem:law}). If $r\neq1$ and $t=2$, the theorem is \cref{prop:t2}. If $r\neq1$ and $t=1$, it is \cref{thm:t1}. Since $t\in\{1,2\}$, these cases cover every $\ff$.
\end{proof}

\section{The square class when \texorpdfstring{$\ff$}{f} is prime to \texorpdfstring{$2$}{2}}\label{sec:square}

Throughout this section $\ff$ is prime to $2$ and $t=1$. Let $\nu$ be as in \cref{lem:setting}(a), whose proof uses only $t=1$. Then $r\neq1$. Indeed, $r=1$ exactly when some unit $u\equiv1\pmod\ff$ has $u'<0$, and then $u^2$ is a power of $\ve=\nu^2$, so $u=\pm\nu^k$ for some $k$, where $u'<0$ forces the sign $-$, so that $-1\equiv1\pmod\ff$, which is impossible as $\ff\neq\OK$ is prime to $2$. So \cref{sec:odd} applies. Let $A=(\OK/4\OK)^\times$ and $A^2$ its subgroup of squares, write $\bar u$ for the image in $A$ of a unit $u$, and let $U_\ff$ be the group of units congruent to $1$ modulo $\ff$.

\begin{lemma}\label{lem:A}
\begin{enumerate}
\item The group $A/A^2$ has order $4$. If $2$ splits in $K$, then $A^2=1$; if $2$ is inert, $A^2$ has order $3$; and if $2\OK=\fp^2$, then $A^2=\{1,(1+\pi)^2\}$ for every $\pi\in\fp\smallsetminus\fp^2$.
\item If $u$ is a unit with $\Nm u=-1$, then $\bar u$, $-\bar u$ and $-1$ are not in $A^2$, and $1$, $-1$, $\bar u$, $-\bar u$ represent the four elements of $A/A^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $2$ splits in $K$, then $\OK/4\OK\cong(\Z/4\Z)^2$, so $A\cong((\Z/4\Z)^\times)^2$ has order $4$ and exponent $2$, and $A^2=1$. If $2$ is inert, $A$ has order $12$, and the kernel of $A\to(\OK/2\OK)^\times$, of order $4$, has exponent $2$, as $(1+2x)^2\equiv1\pmod{4\OK}$; so $A^2$ is the subgroup of order $3$. If $2\OK=\fp^2$, then $\OK/\fp=\F_2$, so $A=(1+\fp)/(1+\fp^4)$ has order $8$. For $x\in\fp^2$, $(1+x)^2=1+2x+x^2\in1+\fp^4$, while for $x\in\fp\smallsetminus\fp^2$, $(1+x)^2\in1+x^2+\fp^3$ is not in $1+\fp^3$. So the kernel of squaring on $A$ is $(1+\fp^2)/(1+\fp^4)$, of order $4$; hence $A^2$ has order $2$, and it contains $(1+\pi)^2\neq1$ for every $\pi\in\fp\smallsetminus\fp^2$. In each case $A/A^2$ has order $4$.
(b) If $u\equiv x^2\pmod{4\OK}$ with $x\in\OK$, then $u'\equiv x'^2$ and $-1=uu'\equiv(xx')^2$ modulo $4\OK\cap\Z=4\Z$, which is impossible. So $\bar u\notin A^2$, and likewise $-\bar u\notin A^2$, as $\Nm(-u)=-1$. Next, $-1=\Nm u$ is a square modulo every odd prime dividing $d_K$, so these primes are congruent to $1$ modulo $4$. Hence either $2$ is unramified in $K$, and then $-1$, of order $2$ in $A$, is not in $A^2$ by (a); or $d_K=4D$ with $D\equiv2\pmod4$, since $D\equiv3\pmod4$ would have a prime factor congruent to $3$ modulo $4$. In the latter case $\OK=\Z[\sqrt D]$ and $\sqrt D\in\fp\smallsetminus\fp^2$, so by (a) $A^2$ consists of $1$ and $(1+\sqrt D)^2=1+D+2\sqrt D\equiv3+2\sqrt D\pmod{4\OK}$, which is not $-1$. So $\bar u$, $-\bar u$ and $-1$ are nontrivial in $A/A^2$, and they are distinct there: $\bar u\neq-\bar u$, $\bar u\neq-1$ and $-\bar u\neq-1$, because $-1$, $-\bar u$ and $\bar u$ are not in $A^2$. By (a), $1$, $-1$, $\bar u$, $-\bar u$ are the four elements of $A/A^2$.
\end{proof}

\begin{lemma}\label{lem:kernel}
$U_\ff=\nu^\Z$, and $\Gal(H_{4\ff\infty_2}/H)\cong A/\bar\nu^\Z$. In particular $H_{4\ff\infty_2}/H$ has exactly one quadratic subextension.
\end{lemma}

\begin{proof}
As $\ff\nmid2$, $-1\notin U_\ff$, so $U_\ff$ is infinite cyclic, generated by some $u_0$. Its totally positive elements form $\ve^\Z=\nu^{2\Z}$, and $u_0^2$ is totally positive, so $u_0=\pm\nu^j$ for some $j$. As $\nu\in u_0^\Z$ and $-1\notin U_\ff$, $U_\ff=\nu^\Z$; in particular every element of $U_\ff$ is positive at $\infty_2$. For an integral ideal $\fm$ there is an exact sequence
\[
\OK^\times\to(\OK/\fm)^\times\times\{\pm1\}\to\Cl_{\fm\infty_2}(K)\to\Cl_K\to1,
\]
the first map sending $u$ to its residue and the sign of $u'$. We compare the sequences for $\fm=4\ff$ and $\fm=\ff$. By the Chinese remainder theorem the kernel of $(\OK/4\ff)^\times\to(\OK/\ff)^\times$ is $A$. If a class in $\Cl_{4\ff\infty_2}(K)$ maps to $1$ in $\Bc$, it maps to $1$ in $\Cl_K$, so it is the image of some $(y,s)$. The image of $(y,s)$ in $(\OK/\ff)^\times\times\{\pm1\}$ comes from a unit $u$, and dividing $(y,s)$ by the image of $u$ we may take $y\in A$ and $s=1$. And $(a,1)$ with $a\in A$ has trivial class if and only if it is the image of a unit $u$, that is, $u\in U_\ff$, $u'>0$ and $\bar u=a$. So the kernel of $\Cl_{4\ff\infty_2}(K)\to\Bc$, which is isomorphic to $\Gal(H_{4\ff\infty_2}/H)$, is $A/\bar\nu^\Z$. By \cref{lem:A}, $\bar\nu\notin A^2$ and $A/A^2$ has order $4$, so $A/A^2\bar\nu^\Z$ has order $2$, and $A/\bar\nu^\Z$ has exactly one subgroup of index $2$.
\end{proof}

\begin{lemma}\label{lem:local}
Let $F$ be a finite extension of $\Q_2$ with ring of integers $\mathcal O_F$, and let $u\in\mathcal O_F^\times$. Then the conductor exponent of $F(\sqrt u)/F$ is at most $v_F(4)$, and $F(\sqrt u)/F$ is unramified if and only if $u\in\mathcal O_F^{\times2}(1+4\mathcal O_F)$.
\end{lemma}

\begin{proof}
For $w\in1+4\mathcal O_F$, the substitution $x=1+2z$ turns $x^2=w$ into $z^2+z=(w-1)/4$, which has coefficients in $\mathcal O_F$ and is separable modulo the maximal ideal; so $F(\sqrt w)/F$ is unramified or trivial. Hence $u$ is a norm from $F(\sqrt w)$, the Hilbert symbol $(u,w)_F$ is $1$, and $w$ is a norm from $F(\sqrt u)$. So $1+4\mathcal O_F$ consists of norms from $F(\sqrt u)$, which is the first assertion, and $F(\sqrt u)/F$ is unramified if $u\in\mathcal O_F^{\times2}(1+4\mathcal O_F)$. Conversely, the unramified quadratic extension of $F$ is $F(\sqrt w)$ with $w=1+4a$, where $a\in\mathcal O_F$ is such that $z^2+z-a$ is irreducible modulo the maximal ideal. So if $F(\sqrt u)/F$ is unramified, then $u$ or $u/w$ is a square in $F$, hence in $\mathcal O_F^\times$.
\end{proof}

\begin{lemma}\label{lem:eps0}
Let $\ve_0>1$ be the fundamental unit of $K$. Then $\Nm\ve_0=-1$, $K(\sqrt{\ve_0})\subset H_{4\infty_2}$, and $\sqrt{\ve_0}\notin H$. So $H(\sqrt{\ve_0})$ is the quadratic subextension of $H_{4\ff\infty_2}/H$.
\end{lemma}

\begin{proof}
As $\nu=\pm\ve_0^k$ for some $k$ and $\Nm\nu=-1$, $\Nm\ve_0=-1$. The extension $K(\sqrt{\ve_0})/K$ is unramified at the primes not dividing $2$, as $\ve_0$ is a unit, and at $\infty_1$, as $\ve_0>0$; at a prime $\fp\mid2$ its conductor exponent is at most $v_\fp(4)$, by \cref{lem:local} for the completion $K_\fp$. So its conductor divides $4\infty_2$. By the Chinese remainder theorem, $A$ is the product of the groups $\mathcal O_\fp^\times/(1+4\mathcal O_\fp)$ over $\fp\mid2$, where $\mathcal O_\fp$ is the ring of integers of $K_\fp$. As $\bar\ve_0\notin A^2$ (\cref{lem:A}(b)), \cref{lem:local} shows that $K(\sqrt{\ve_0})/K$ is ramified at some prime above $2$, while $H/K$ is not, as $\ff$ is prime to $2$. So $\sqrt{\ve_0}\notin H$, and $H(\sqrt{\ve_0})\subset H_{4\ff\infty_2}$ is quadratic over $H$; \cref{lem:kernel} gives the last assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:square}]
By \cref{lem:eps0}, $\Nm\ve_0=-1$. Let $M=H(\sqrt{\ep_1})$, which is abelian over $K$ by \cref{thm:t1}. We show that its conductor divides $4\ff\infty_2$. The places of $M$ above $\infty_1$ are real, as the conjugates of $\ep_1$ there are positive \eqref{E:thm10}. At a prime $\fp\nmid2\ff$, $M/K$ is unramified, as $\ep_1$ is a unit. Let $\fp$ divide $2\ff$, let $\fP$ be a prime of $M$ above $\fp$, let $G=\Gal(M_\fP/K_\fp)$, with ramification groups $G_u$ in the lower numbering and $G^u$ in the upper numbering, and let $N\subset G$ be the subgroup fixing the completion $H_\fP$ of $H$. If $\fp\mid\ff$, then $\fp\nmid2$, so $M/H$ is unramified above $\fp$ and $G_0\cap N=1$. As $G^uN/N=(G/N)^u$ and $G^u\subset G_0$ for $u\ge0$, $G^u$ maps isomorphically onto $(G/N)^u$, and the conductor exponent of $M/K$ at $\fp$ equals that of $H/K$, which is at most $v_\fp(\ff)$. If $\fp\mid2$, then $H/K$ is unramified at $\fp$, so $G_0\subset N$ and $N_u=G_u\cap N=G_u$ for $u\ge0$. Then $G$ and $N$ have the same Herbrand function and the same upper numbering filtration. So the conductor exponent of $M/K$ at $\fp$ equals that of $M_\fP/H_\fP$, which is at most $v_\fp(4)$ by \cref{lem:local}, as $H_\fP/K_\fp$ is unramified. Hence $M\subset H_{4\ff\infty_2}$, and by \cref{lem:kernel,lem:eps0}, $M=H$ or $M=H(\sqrt{\ve_0})$. Write $\sqrt{\ep_1}=x+y\sqrt{\ve_0}$ with $x,y\in H$. Squaring, $2xy\sqrt{\ve_0}\in H$, so $xy=0$: either $\ep_1=x^2$ or $\ep_1\ve_0=(y\ve_0)^2$. Not both hold, as $\sqrt{\ve_0}\notin H$. By \cref{cor:ratio}, $\ep_b/\ep_1$ is a square in $H$, so the same alternative holds for every $b\in\Bc$, and $\sqrt{\ep_b}\in H(\sqrt{\ve_0})$.
\end{proof}

\subsection{An example}\label{sec:example}
Let $K=\Q(\sqrt5)$, with fundamental unit $\phi=(1+\sqrt5)/2$, and let $\ff=((11-\sqrt5)/2)$, a prime of norm $29$, with $\sqrt5\equiv11$ and $\phi\equiv6\pmod\ff$. As $\phi^7\equiv-1$ and $\phi^2\equiv7\pmod\ff$, the totally positive units congruent to $1$ modulo $\ff$ are the powers of $\ve=\phi^{14}$, and $\nu=-\phi^7$ is as in \cref{lem:setting}(a); so $t=1$. Here $\Bc$ is cyclic of order $4$, generated by the class of $(2)$, and $r$ is the class of $(4)$. We write $\ep_{(\alpha)}$ and $\Theta_{(\alpha)}$ for $\ep_b$ and $\Theta_b$ with $b$ the class of $(\alpha)$. We find that
\[
\ep_{(1)}=5.23870831363005236102\ldots,\qquad\ep_{(2)}=1.22861876183678424921\ldots,
\]
$\ep_{(4)}=\ep_{(1)}^{-1}$ and $\ep_{(8)}=\ep_{(2)}^{-1}$ are the roots of
\[
X^4-(3+2\sqrt5)X^3+\frac{15+5\sqrt5}2X^2-(3+2\sqrt5)X+1,
\]
which is irreducible over $K$; so $H=K(\ep_{(1)})$.

The prime $\fq=(8+\sqrt5)$, of norm $59$, is in the class of $(2)$, and $\nu\equiv8\pmod\fq$ has order $m=58$. So $\fq$ is an auxiliary prime, $\nu$ has one orbit, and each $\Theta_c$ is a single value $E_{I,\eta}(1+h)$, with $I=\ff\fa^{-1}$ for $\fa$ admissible for $c$ and $\eta=\nu^{58}$. Here
\[
\prod_{c\in\Bc}(X-\Theta_c)=X^4+\frac{3-\sqrt5}2X^3-(1+2\sqrt5)X^2+\frac{3-\sqrt5}2X+1,
\]
$\Theta_{(1)}$ and $\Theta_{(4)}$ are positive and $\Theta_{(2)}$ and $\Theta_{(8)}$ negative, and, as \cref{prop:theta-real,prop:theta-artin} say, $\Theta_c^2=\ep_c/\ep_{c[\fq]}$ in $H$ for every $c$. As the class of $\fq$ generates $\Bc$, these identities exhibit each $\ep_b/\ep_{(1)}$ as a square in $H$ (\cref{cor:ratio}). Finally, $\ep_{(1)}$ is not a square in $H$, but
\[
\sqrt{\ep_{(1)}\phi}=1-\frac{9+5\sqrt5}2\,\ep_{(1)}+(6+2\sqrt5)\,\ep_{(1)}^2-\phi\,\ep_{(1)}^3\in H.
\]
So $\ep_b\phi$ is a square in $H$ for every $b$, and $H(\sqrt{\ep_b})=H(\sqrt\phi)$.

\subsection{A question}

\begin{question}\label{q:square}
Let $\ff$ be prime to $2$ with $t=1$. Which of $\ep_1$ and $\ep_1\ve_0$ is a square in $H$? Is it always $\ep_1\ve_0$, so that $H(\sqrt{\ep_b})=H(\sqrt{\ve_0})$ for every $b\in\Bc$?
\end{question}

We find that the answer is yes at all $884$ moduli $\ff$ prime to $2$ with $\Nm\ff\le300$, $t=1$ and $|\Bc|\le16$ over the fields $\Q(\sqrt D)$ with $D<200$ squarefree; there are $35$ such fields with at least one such modulus (the list is in \cite{Record}). When a prime above $2$ divides $\ff$, \cref{thm:square} does not apply, and $\ep_1$ itself can be a square in $H$: for $K=\Q(\sqrt5)$ and $\ff=2\fp_{19}$ with $\fp_{19}=((9+\sqrt5)/2)$, where $t=1$, $r\neq1$ and $\Bc$ is cyclic of order $6$, $\ep_1$ is a square in $H$ and $\ep_1\phi$ is not.

\appendix
\providecommand{\HH}{\mathbb{H}}

\section{Results of Radchenko and Wheeler's first paper}\label{app:rw1}

The proofs in \cite{RW2} of \eqref{E:pos}--\eqref{E:thm10} use results of \cite{RW1} at the attracting fixed point (\cref{sec:A-setting}). Several of these are stated in \cite{RW1} without proof, or proved there at the repelling fixed point; we prove them here, each under its number in \cite{RW1}, with the facts \eqref{A:cont}--\eqref{A:index} they rest on. They are Proposition~2(ii), stated without proof (\cref{prop:A-HJ}); Proposition~1, stated as following from the modularity of the Jacobi theta function, and with it Theorem~2,~(5) (\cref{prop:A-reflection,cor:A-five}); Proposition~7, stated without proof, and with it Corollary~1 (\cref{prop:A-seven,cor:A-conj}); Theorem~2, (6) and~(7), proved at the repelling fixed point (\cref{thm:A-system}); Theorems~1 and~11, whose proof for even $N$ uses \cite[Proposition~9]{RW1} at points of order~$2$ (\cref{lem:A-index2}, from \cite[(11)]{RW2}, and \cref{thm:A-2adic}); and Remarks~3 and~4, stated without proof (\cref{lem:A-rem3,lem:A-rem4}). For the other results of \cite{RW1} used in \cite{RW2} we refer to \cite{RW1}; among them, \cite[Proposition~8]{RW1} for $r\ge1$ uses $\mu_{\gamma^r}=\mu_\gamma^r$, which is shown at the end of \cite[App.~A]{RW2}.

\subsection{Setting}\label{sec:A-setting}
We write $e(x)=\exp(2\pi ix)$, $\HH$ for the upper half plane, and, for $g=\begin{psmallmatrix}a_g&b_g\\c_g&d_g\end{psmallmatrix}\in\mathrm{SL}_2(\Z)$, $j_g(\tau)=c_g\tau+d_g$ and $D_g=\{\tau\in\C:j_g(\tau)\notin\R_{\le0}\}$. For $\gamma=\begin{psmallmatrix}a&b\\c&d\end{psmallmatrix}\in\mathrm{SL}_2(\Z)$, $m,n\in\Z$, $\tau\in\C\smallsetminus\R$ and $q=e(\tau)$, $\tilde q=e(\gamma\tau)$,
\[
\Phi_{\gamma,m,n}(z;\tau)=\frac{(q^me(z);q)_\infty}{(\tilde q^ne(z/j_\gamma(\tau));\tilde q)_\infty}
\]
\cite[(1)]{RW1}, with $(x;q)_\infty=1/(xq^{-1};q^{-1})_\infty$ when $|q|>1$ \cite[App.~A.1]{RW1}, and, for $z\in\HH$, $\mu_\gamma=\eta(\gamma z)/(\eta(z)\sqrt{j_\gamma(z)})$, with the principal square root. We use the following facts of \cite[\S2.2]{RW1}:
\begin{enumerate}[label=(\Alph*),ref=\Alph*]
\item\label{A:cont} $\Phi_{\gamma,m,n}$ continues to a meromorphic function of $(z,\tau)$ on $\C\times D_\gamma$, whose zeros and poles lie on the lines $z\in\Z\tau+\Z$;
\item\label{A:refl} $\Phi_{\delta\gamma\delta,1-m,1-n}(z;-\tau)=\Phi_{\gamma,m,n}(z;\tau)^{-1}$, where $\delta=\mathrm{diag}(1,-1)$;
\item\label{A:index} if $\tau^*\in D_\gamma$ is fixed by $\gamma$, $q^me(z^*)=\tilde q^ne(z^*/j_\gamma(\tau^*))$ at $\tau=\tau^*$, and $z^*+(m+i)\tau^*\notin\Z$ for $0\le i<k$ (for $k\le i<0$ if $k<0$), then $\Phi_{\gamma,m+k,n+k}(z^*;\tau^*)=\Phi_{\gamma,m,n}(z^*;\tau^*)$ \cite[(16)]{RW1}.
\end{enumerate}
We prove \eqref{A:cont} in \cref{sec:A-system}, after \eqref{A:fad}; the proof uses only Faddeev's integral and identities of the products. Then \eqref{A:refl} and \eqref{A:index} follow from the product formula at $\tau\notin\R$ together with \eqref{A:cont}. We add the last condition in \eqref{A:index} to \cite[(16)]{RW1}; it is needed: at $\tau^*=\tau_0$ below, $z^*=0$, $m=n=0$ and $k=1$, \eqref{A:indexrel} and \cref{prop:A-first} give $\Phi_{\gamma,1,1}(0;\tau_0)=\ve^{-1}\Phi_{\gamma,0,0}(0;\tau_0)$, with $\Phi_{\gamma,0,0}(0;\tau_0)\neq0$.

From now on $\gamma$ is hyperbolic with $c>0$ and trace $N+2$, $N\ge1$, and $\tau_0$ is its attracting fixed point, the one with $\ve=j_\gamma(\tau_0)>1$; then $\ve+\ve^{-1}=N+2$. Vectors in $\Z^2$ are rows. For $u\in\Z^2$, $F^\pm_\gamma(u)=\ve^{\pm1/2}$ if $u\in\Lambda=\Z^2(\gamma-I)$, and otherwise
\[
F^\pm_\gamma(u)=\mu_\gamma\Phi_{\gamma,u_1,0}(z_u;\tau_0),\qquad z_u=\frac{u_1\tau_0+u_2}{\ve^{-1}-1}
\]
\cite[(2)]{RW1}. Let $\omega(v,w)=v_1w_2-v_2w_1$, $\br{u}_\gamma=(-1)^{u_1+u_2+u_1u_2}e(\omega(u\gamma,u)/2N)$ and $\br{u;v}_\gamma=e(\omega(u\gamma-u,v)/N)$ \cite[(3)]{RW1}, and $G=\Z^2/\Lambda$, of order $N$. $\br\cdot_\gamma$ is $\Lambda$-periodic \cite[\S1]{RW1}, and so is $F^\pm_\gamma$ \cite[Lemma~2]{RW1}; $z_u\in\Z\tau_0+\Z$ exactly when $u\in\Lambda$.

For a pseudolattice $I$ with period $\ve$, \cite[Definition~1]{RW2} takes an oriented basis $(\beta_1,\beta_2)$ of $I$ with $\beta_2$ totally positive; then $\tau=\beta_1/\beta_2$ satisfies $\tau>\tau'$, and the matrix $\gamma$ of multiplication by $\ve$ in this basis has $c(\tau-\tau')=\ve-\ve'>0$, so $c>0$ and $\tau$ is the attracting fixed point of $\gamma$, with $j_\gamma(\tau)=\ve$. Thus every value $E_{I,\ve}(x)$ in \cite{RW2} is a value $F^+_\gamma(u)$ at an attracting fixed point with $c>0$ (with $E_{I,\ve}(0)=\sqrt\ve=F^+_\gamma(0)$), and only that case of the statements below is used there.

\subsection{Preliminaries}

\begin{lemma}\label{lem:A-eta}
Let $\gamma\in\mathrm{SL}_2(\Z)$ have trace greater than $2$, and let $\tau_1$ be a fixed point of $\gamma$; then $j_\gamma(\tau_1)$, an eigenvalue of $\gamma$, is positive. Then $\mu_{g\gamma g^{-1}}=\mu_\gamma$ for every $g\in\mathrm{SL}_2(\Z)$, $\mu_{\gamma^{-1}}=\mu_\gamma^{-1}$, $\mu_{\gamma^r}=\mu_\gamma^r$ for $r\ge1$, and $\mu_{\delta\gamma\delta}=\cj{\mu_\gamma}=\mu_\gamma^{-1}$; this last relation holds for every $\gamma\in\mathrm{SL}_2(\Z)$ with $c\neq0$.
\end{lemma}

\begin{proof}
For $h\in\mathrm{SL}_2(\Z)$ and $z\in\HH$, $\eta(hz)=\mu_h\sqrt{j_h(z)}\,\eta(z)$. Computing $\eta(g\gamma z)$, $\eta(\gamma^{-1}(\gamma z))$ and $\eta(\gamma^rz)$ in two ways, with the cocycle relation for $j$, gives the first three relations up to a factor $\pm1$, a quotient of products of principal square roots, continuous on $\HH$ and so constant. As $z\to\tau_1$ vertically, the automorphy factors of $\gamma$, $\gamma^{-1}$ and $\gamma^r$ involved tend to positive numbers, and so do those of $g$ and $g\gamma g^{-1}$ if $j_g(\tau_1)>0$; so the factor is $1$, as in \cite[App.~B]{RW2} for the first relation and at the end of \cite[App.~A]{RW2} for the third. If $j_g(\tau_1)<0$, replace $g$ by $-g$, which gives the same $g\gamma g^{-1}$. For the last relation, as in the proof of \cite[Proposition~8]{RW2}: for $z=-\bar w$ with $w\in\HH$, $(\delta\gamma\delta)z=-\cj{\gamma w}$, $\eta(-\bar w)=\cj{\eta(w)}$ and $j_{\delta\gamma\delta}(z)=\cj{j_\gamma(w)}$, which is not real as $c\neq0$, and the principal root commutes with conjugation off $\R_{\le0}$; so $\mu_{\delta\gamma\delta}=\cj{\mu_\gamma}$. Finally $|\mu_\gamma|=1$, as $\eta^{24}$ is a modular form of weight $12$, so that $\mu_\gamma^{24}=1$.
\end{proof}

\begin{lemma}\label{lem:A-quotient}
Let $u\in\Z^2\smallsetminus\Lambda$ and $r=u(I-\gamma)^{-1}\in\Q^2\smallsetminus\Z^2$. For $\tau\in\HH$ put
\[
\mathcal Q_{\gamma,r}(\tau)=\frac{(e(r_1\tau+r_2);e(\tau))_\infty}{(e(r_1\gamma\tau+r_2);e(\gamma\tau))_\infty}.
\]
Then $\mathcal Q_{\gamma,r}(\tau)=\Phi_{\gamma,u_1,0}((r\gamma)_1\tau+(r\gamma)_2;\tau)$ on $\HH$, and the right side is meromorphic on $D_\gamma$, holomorphic at $\tau_0$, with value $\mu_\gamma^{-1}F^\pm_\gamma(u)$ there.
\end{lemma}

\begin{proof}
The identity on $\HH$ is the one in the change of basis of \cite[App.~B]{RW2}, whose $r$, given there by $\ve^{-1}z_u=r_1\tau_0+r_2$, is ours, and whose first index $r_1-(r\gamma)_1$ is $u_1$, as $r(\gamma-I)=-u$. At $\tau_0$ the argument $(r\gamma)_1\tau_0+(r\gamma)_2=\ve(r_1\tau_0+r_2)$ is $z_u$, which is not in $\Z\tau_0+\Z$ because $u\notin\Lambda$. So, by \eqref{A:cont}, the right side is meromorphic on $D_\gamma$ and holomorphic at $\tau_0$, with value $\Phi_{\gamma,u_1,0}(z_u;\tau_0)=\mu_\gamma^{-1}F^\pm_\gamma(u)$.
\end{proof}

\begin{lemma}[conjugation invariance]\label{lem:A-conjinv}
Let $g\in\mathrm{SL}_2(\Z)$ be such that $\gamma'=g\gamma g^{-1}$ has positive lower left entry, and let $s$ be the sign of $j_g(\tau_0)$. Then $g\tau_0$ is the attracting fixed point of $\gamma'$, $j_{\gamma'}(g\tau_0)=\ve$, and $F^\pm_{\gamma'}(s\,ug^{-1})=F^\pm_\gamma(u)$ for every $u\in\Z^2$.
\end{lemma}

\begin{proof}
By the cocycle relation and $\gamma\tau_0=\tau_0$, $j_{\gamma'}(g\tau_0)=j_g(\gamma\tau_0)j_\gamma(\tau_0)/j_g(\tau_0)=\ve$. Since $\Lambda'=\Z^2(\gamma'-I)=\Lambda g^{-1}$, the case $u\in\Lambda$ is $\ve^{\pm1/2}=\ve^{\pm1/2}$. Let $u\notin\Lambda$. If $s=1$, the assertion is the change of basis by $g$ in \cite[App.~B]{RW2}: it replaces $\tau_0$, $r=u(I-\gamma)^{-1}$ and $\gamma$ by $g\tau_0$, $rg^{-1}$ and $\gamma'$, so $u$ by $ug^{-1}$ in \cref{lem:A-quotient}, and uses $\mu_{\gamma'}=\mu_\gamma$ (\cref{lem:A-eta}). If $s=-1$, apply this to $-g$, for which $(-g)\gamma(-g)^{-1}=\gamma'$, $(-g)\tau_0=g\tau_0$, $j_{-g}(\tau_0)>0$ and $u(-g)^{-1}=-ug^{-1}$.
\end{proof}

By \cref{lem:A-quotient}, for $u\notin\Lambda$ the number $\mu_\gamma/F^\pm_\gamma(u)$ is the value at $\tau_0$ of the Shintani--Faddeev modular cocycle of \cite{Kopp25} with characteristics $(-r_2,r_1)$, where $r=u(I-\gamma)^{-1}$, and \cref{lem:A-conjinv} is the case $\det g=1$ of \cite[Theorem~4.37]{Kopp25} (compare \cite[Proposition~2.1]{AFK26}).

\begin{proposition}[{\cite[Proposition~2(ii)]{RW1}}]\label{prop:A-HJ}
Let $\gamma=\prod_{j=1}^rT^{b_j}S$ with integers $b_j\ge2$, $T=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}$ and $S=\begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix}$. Let $m,n\in\Z$, put $m_r=m$, $m_0=n$, and let $m_1,\dots,m_{r-1}\in\Z$ be arbitrary. Put $\tau_r=\tau$, $z_r=z$, $\tau_{j-1}=b_j-1/\tau_j$ and $z_{j-1}=z_j/\tau_j$. Then
\begin{equation}\label{eq:A-HJ}
\Phi_{\gamma,m,n}(z;\tau)=\prod_{j=1}^r\Phi_{S,0,0}(z_j+m_j\tau_j-m_{j-1};\tau_j)
\end{equation}
as meromorphic functions of $(z,\tau)$ on $\C\times W$, where
\[
W=\{\tau:j_\gamma(\tau)\notin\R_{\le0},\ \tau_j\notin\R_{\le0}\text{ for }1\le j\le r\},
\]
a connected open set containing $\HH\cup-\HH$ and every real $\tau>1$. If $\gamma$ is hyperbolic, $W$ contains its attracting fixed point.
\end{proposition}

\begin{proof}
Each $T^{b}S$ with $b\ge2$ maps the closed arc $[1,\infty]$ of $\mathbb P^1(\R)$ into $[b-1,b]$; so $\gamma$ maps it into itself, and $\gamma(\infty)\in[b_1-1,b_1]$ is finite, that is $c\neq0$. If $\tau>1$, then $\tau_{j-1}=b_j-1/\tau_j\in(b_j-1,b_j)\subset(1,\infty)$ by descending induction from $j=r$, and $j_\gamma(\tau)=\tau_1\tau_2\cdots\tau_r>1$, because $j_{gh}(\tau)=j_g(h\tau)j_h(\tau)$ and $j_{T^bS}(\tau)=\tau$; so $(1,\infty)\subset W$, and $c>0$. As $c\neq0$, $j_\gamma(\tau)\notin\R_{\le0}$ for $\tau\notin\R$, and $\tau\mapsto b-1/\tau$ preserves $\HH$ and $-\HH$; so $W\supseteq\HH\cup-\HH$. Since $W$ is open and contains real points, each of which has a disc in $W$ meeting both $\HH$ and $-\HH$, it is connected.

For $g\in\mathrm{SL}_2(\Z)$ write $g(z;\tau)=(z/j_g(\tau);g\tau)$; this is a left action, by the cocycle relation for $j$. On $\HH$ the cocycle relation
\[
\Phi_{\gamma\gamma',m,n}(z;\tau)=\Phi_{\gamma,k,n}(\gamma'(z;\tau))\,\Phi_{\gamma',m,k}(z;\tau)\qquad(k\in\Z)
\]
\cite[(17)]{RW1} holds because the middle Pochhammer factors cancel and $z/j_{\gamma'}(\tau)j_\gamma(\gamma'\tau)=z/j_{\gamma\gamma'}(\tau)$. Iterating it along $\gamma=(T^{b_1}S)(T^{b_2}S\cdots T^{b_r}S)$ with the intermediate indices $m_j$ gives $\Phi_{\gamma,m,n}(z;\tau)=\prod_{j=1}^r\Phi_{T^{b_j}S,m_j,m_{j-1}}(z_j;\tau_j)$, since $(T^{b_{j+1}}S\cdots T^{b_r}S)(z;\tau)=(z_j;\tau_j)$. For $c=1$ and $\tau\in\HH$, $\Phi_{T^bS,m,n}(z;\tau)=(q^me(z);q)_\infty/(e(-1/\tau)^ne(z/\tau);e(-1/\tau))_\infty$, and $\Phi_{S,0,0}(z+m\tau-n;\tau)$ has the same numerator and denominator. This gives \eqref{eq:A-HJ} for $\tau\in\HH$, where every $\tau_j\in\HH$. Both sides are meromorphic on $\C\times W$: each $\tau_j$ is a M\"obius function of $\tau$, finite on $W$, and $\Phi_{S,0,0}(Z;T)$ is meromorphic on $\C\times(\C\smallsetminus\R_{\le0})$ by \eqref{A:cont}. They agree on $\C\times\HH$, hence on $\C\times W$.

If $\gamma$ is hyperbolic, the iterates of a point of the arc other than the repelling fixed point tend to the attracting one, which therefore lies in the arc; it is not $\infty$, as $\gamma(\infty)\le b_1$, nor $1$, as the fixed points are irrational, so it is greater than $1$, and there $j_\gamma=\tau_1\cdots\tau_r>1$, so it is the point $\tau_0$ of \cref{sec:A-setting}.
\end{proof}

\subsection{The reflection formula and the conjugation formula}\label{sec:A-reflection}

\begin{proposition}[{\cite[Proposition~1]{RW1}}]\label{prop:A-reflection}
Let $\gamma\in\mathrm{SL}_2(\Z)$ have $c\neq0$ and let $m,n\in\Z$. As meromorphic functions of $(z,\tau)$ on $\C\times D_\gamma$,
\[
\Phi_{\gamma,m+1,n+1}(z;\tau)\,\Phi_{\gamma,-m,-n}(-z;\tau)=\mu_\gamma^{-2}(-1)^{m+n}e\bigl(Q_{\gamma,m,n}(z,\tau)\bigr),
\]
where $Q_{\gamma,m,n}(z,\tau)=-\frac12\Bigl[\frac{cz^2}{c\tau+d}+\Bigl(2m+1-\frac{2n+1}{c\tau+d}\Bigr)z+B_2(m+1)\tau-B_2(n+1)\frac{a\tau+b}{c\tau+d}\Bigr]$ and $B_2(x)=x^2-x+\frac16$.
\end{proposition}

\begin{proof}
Put $j=c\tau+d$. By the product formula, $\Phi_{\gamma,1,1}(z;\tau)=\Phi_{\gamma,0,0}(z;\tau)(1-e(z/j))/(1-e(z))$ for $\tau\notin\R$. So the case $m=n=0$ is \cite[Theorem~4.31]{Kopp25}, which holds on $\C\times D_\gamma$: there $\sigma_\gamma(z,\tau)$ is $\Phi_{\gamma,0,0}(z;\tau)^{-1}$, Kopp's domain $D_\gamma$ is ours, and his $\psi^2(\gamma)$ is $\mu_\gamma^2$. For $\tau\in\HH$, raising $m$ by one multiplies both sides by $-q^{-m-1}e(-z)$, and raising $n$ by one multiplies both by $-\tilde q^{\,n+1}e(z/j)$, by the product formula. So the identity holds on $\C\times\HH$ for all $m,n$, and on $\C\times D_\gamma$ by \eqref{A:cont}, as $D_\gamma$ is connected.
\end{proof}

\begin{lemma}\label{lem:A-Q}
For $u\in\Z^2$, $-2Q_{\gamma,u_1,0}(z_u,\tau_0)=\omega(u\gamma,u)/N-u_2-u_1u_2$.
\end{lemma}

\begin{proof}
Put $w=u_1\tau_0+u_2$, so $z_u=\ve w/(1-\ve)$. As $\gamma\tau_0=\tau_0$, $j=\ve$, $B_2(u_1+1)-B_2(1)=u_1^2+u_1$ and $(1-\ve)^2=\ve N$,
\[
-2Q=\frac{cw^2}N+\frac{((2u_1+1)\ve-1)w}{1-\ve}+(u_1^2+u_1)\tau_0.
\]
Let $R=-2Q-cw^2/N+u_2+u_1u_2$. Using $N/(1-\ve)=\ve^{-1}-1$ and $\ve+\ve^{-1}=N+2$, $NR=2u_1(1-\ve)w+Nu_1^2\tau_0+Nu_1u_2$. With $\ve=c\tau_0+d$, $c\tau_0^2=(a-d)\tau_0+b$ and $N=a+d-2$, this equals $(d-a)u_1^2\tau_0+(a-d)u_1u_2-2bu_1^2-2cu_1u_2\tau_0=\omega(u\gamma,u)-cw^2$, since $\omega(u\gamma,u)=cu_2^2+(a-d)u_1u_2-bu_1^2$ and $cw^2=u_1^2((a-d)\tau_0+b)+2cu_1u_2\tau_0+cu_2^2$.
\end{proof}

\begin{corollary}[{\cite[Theorem~2, (5)]{RW1}}]\label{cor:A-five}
For every $u\in\Z^2$, $F^+_\gamma(u)F^-_\gamma(-u)=\br{u}_\gamma^{-1}$.
\end{corollary}

\begin{proof}
For $u\in\Lambda$ both sides are $1$. For $u\notin\Lambda$, as $z_{-u}=-z_u$,
\[
F^+_\gamma(u)F^-_\gamma(-u)=\mu_\gamma^2\Phi_{\gamma,u_1,0}(z_u;\tau_0)\Phi_{\gamma,-u_1,0}(-z_u;\tau_0).
\] Since $z_u+u_1\tau_0-z_u/\ve=-u_2$, the hypothesis of \eqref{A:index} holds at $(m,n)=(u_1,0)$ with $k=1$, and $z_u+u_1\tau_0\notin\Z$ because $z_u\notin\Z\tau_0+\Z$; so $\Phi_{\gamma,u_1,0}(z_u;\tau_0)=\Phi_{\gamma,u_1+1,1}(z_u;\tau_0)$. By \cref{prop:A-reflection} at $(u_1,0)$ and the real point $\tau_0\in D_\gamma$, the product of the two values of $\Phi$ is $\mu_\gamma^{-2}(-1)^{u_1}e(Q_{\gamma,u_1,0}(z_u,\tau_0))$, and by \cref{lem:A-Q} this is $\mu_\gamma^{-2}\br{u}_\gamma^{-1}$.
\end{proof}

For $u\notin\Lambda$, \cref{cor:A-five} is \cite[Theorem~4.36]{Kopp25} at $\tau_0$, with Kopp's characters $\psi^2$ and $\chi_r$ \cite[\S2.5 and Theorem~2.14]{Kopp25}, the second taking the value $\chi_{(-r_2,r_1)}(\gamma)=\br u_\gamma$.

\begin{proposition}[{\cite[Proposition~7]{RW1}}]\label{prop:A-seven}
For every $u\in\Z^2$, $\cj{F^\pm_\gamma(u)}=F^\mp_\gamma(-u)^{-1}$.
\end{proposition}

\begin{proof}
For $u\in\Lambda$ this is $\cj{\ve^{\pm1/2}}=\ve^{\pm1/2}$. For $\tau\in\HH$, $\cj{\Phi_{\gamma,m,n}(z;\tau)}=\Phi_{\gamma,1-m,1-n}(-\bar z;\bar\tau)^{-1}$: indeed $\cj{(q^me(z);q)_\infty}=(e(-m\bar\tau-\bar z);e(-\bar\tau))_\infty=1/(e((1-m)\bar\tau-\bar z);e(\bar\tau))_\infty$ by the convention for $|e(\bar\tau)|>1$, and likewise for the denominator, as $\gamma\bar\tau=\cj{\gamma\tau}$. Both sides are antimeromorphic on $\C\times D_\gamma$, which is stable under conjugation, and they agree on $\C\times\HH$, so, by the identity theorem for their conjugates, they agree on $\C\times D_\gamma$; at $(z_u,\tau_0)$, both real, $\cj{\Phi_{\gamma,u_1,0}(z_u;\tau_0)}=\Phi_{\gamma,1-u_1,1}(-z_u;\tau_0)^{-1}$. Since $q^{-u_1}e(-z_u)=e(-z_u/\ve)$ at $\tau_0$ and $-z_u-u_1\tau_0\notin\Z$, \eqref{A:index} with $k=1$ gives $\Phi_{\gamma,1-u_1,1}(-z_u;\tau_0)=\Phi_{\gamma,-u_1,0}(z_{-u};\tau_0)$. With $|\mu_\gamma|=1$, $\cj{F^\pm_\gamma(u)}=\mu_\gamma^{-1}\Phi_{\gamma,-u_1,0}(z_{-u};\tau_0)^{-1}=F^\mp_\gamma(-u)^{-1}$.
\end{proof}

\begin{corollary}[{\cite[Corollary~1, (28)]{RW1}}]\label{cor:A-conj}
For every $u\in\Z^2$, $\cj{F^\pm_\gamma(u)}=\br{u}_\gamma F^\pm_\gamma(u)$.
\end{corollary}

\begin{proof}
By \cref{prop:A-seven} and \cref{cor:A-five}, $\cj{F^+_\gamma(u)}=F^-_\gamma(-u)^{-1}=\br{u}_\gamma F^+_\gamma(u)$; and \cref{cor:A-five} at $-u$, with $\br{-u}_\gamma=\br{u}_\gamma$, gives $\cj{F^-_\gamma(u)}=F^+_\gamma(-u)^{-1}=\br{u}_\gamma F^-_\gamma(u)$.
\end{proof}

\Cref{cor:A-five} is \cite[(4)]{RW2} for $x\neq0$, that is \eqref{E:refl}; the case $x=0$ of \cite[(4)]{RW2} is the first assertion of \cref{thm:A-system} below. \Cref{cor:A-conj} is \cite[(7)]{RW2}, that is \eqref{E:conj}.

\subsection{The system at the attracting fixed point}\label{sec:A-system}

\begin{theorem}[{\cite[Theorem~2, (6) and (7)]{RW1}}]\label{thm:A-system}
Let $\gamma$, $\tau_0$, $\ve$, $N$ and $F^\pm_\gamma$ be as in \cref{sec:A-setting}. Then $F^+_\gamma(0)^2=\sqrt NF^+_\gamma(0)+1$,
\begin{equation}\label{eq:A-six}
\frac1{\sqrt N}\sum_{x\in G}\br{x;u}_\gamma F^+_\gamma(x)=\frac{\mu_\gamma}{F^-_\gamma(u)}\qquad(u\in\Z^2),
\end{equation}
and, for all $u,v\in\Z^2$ not both in $\Lambda$,
\begin{equation}\label{eq:A-sevenid}
\frac1{\sqrt N}\sum_{x\in G}\br{x;u}_\gamma\frac{F^+_\gamma(x)}{F^-_\gamma(x+v)}=\frac{F^+_\gamma(u+v)}{F^-_\gamma(u)F^-_\gamma(v)}.
\end{equation}
\end{theorem}

The first assertion holds because $(\ve^{1/2}-\ve^{-1/2})^2=\ve+\ve^{-1}-2=N$ and $\ve>1$. In \cite{RW1} the theorem is stated at a fixed point of $\gamma$; the printed proof of \eqref{eq:A-six} and \eqref{eq:A-sevenid} assumes $0<\ve<1$, that is, the repelling fixed point, and states that the case $\ve>1$ follows from a similar argument. We give a proof at the attracting fixed point, the only case used in \cite{RW2} (\cref{sec:A-setting}), on contours tilted below the real axis; \cref{prop:A-six,prop:A-good} carry out the residue argument of \cite[\S3.2]{RW1} there. It rests on the facts of \cref{sec:A-setting} and \cref{sec:A-reflection}, on \cref{lem:A-eta,lem:A-conjinv}, and on the following facts of \cite[\S\S2.1--2.2]{RW1}, valid as identities of meromorphic functions on $\C\times D_\gamma$ and so at real $\tau$ with $c\tau+d>0$. Let $\gamma=\begin{psmallmatrix}a&b\\c&d\end{psmallmatrix}$ with $c>0$, let $\tau\in\R$ be irrational with $j=c\tau+d>0$, $q=e(\tau)$, $\tilde q=e(\gamma\tau)$ (so $|q|=|\tilde q|=1$), $\Phi_S=\Phi_{S,0,0}$, and $f_M(z)=\Phi_{\gamma,M,0}(z;\tau)$.
\begin{enumerate}[label=(\Alph*),ref=\Alph*,start=4]
\item\label{A:indexrel} $\Phi_{\gamma,m+1,n}(z)=(1-q^me(z))^{-1}\Phi_{\gamma,m,n}(z)$ and $\Phi_{\gamma,m,n+1}(z)=(1-\tilde q^ne(z/j))\Phi_{\gamma,m,n}(z)$.
\item\label{A:transl} $\Phi_{\gamma,m,n}(z+a\tau+b)=\Phi_{\gamma,m+a,n+1}(z)$ and $\Phi_{\gamma,m,n}(z+\tau)=\Phi_{\gamma,m+1,n+d}(z)$; also $\Phi_{\gamma,m,n}(z+j)=\Phi_{\gamma,m+c,n}(z)$ and $\Phi_{\gamma,m,n}(z+1)=\Phi_{\gamma,m,n-c}(z)$.
\item\label{A:prod} $\Phi_{\gamma,M,n}(z;\tau)=\prod_{i=0}^{c-1}\Phi_S(z+(M+i)\tau+k_i;j)$ with $k_i=\lfloor(d(M+i)-n)/c\rfloor$ \cite[Proposition~2(i)]{RW1}.
\item\label{A:fad} $\Phi_S$ is holomorphic and nowhere zero near every $(Z,T)\in\C^2$ with $T>0$ and $-1<\mathrm{Re}\,Z<T$, and there $\Phi_S(Z;T)=\phi_b(x)$ with $b=\sqrt T$ and $x=i(Z+(1-T)/2)/b$, where $\log\phi_b(x)=\int_{\R+i\eta}\frac{e^{-2ixw}}{4\sinh(bw)\sinh(w/b)}\frac{dw}w$ for $\mathrm{Re}\,b>0$, $|\mathrm{Im}\,x|<\mathrm{Re}(b+b^{-1})/2$ and any $0<\eta<\pi\min(\mathrm{Re}\,b,\mathrm{Re}\,b/|b|^2)$ (Faddeev's function; \cite[\S2.1]{RW1}).
\end{enumerate}
The first two follow from the product formula on $\HH$. For \eqref{A:prod} on $\HH$, a theorem of Garoufalidis, Kashaev and Zagier \cite[Proposition~2(i)]{RW1}: as $e(j)=q^c$ the numerators multiply to $(q^Me(z);q)_\infty$; and writing $(M+i)\tau+k_i=\alpha_i(a\tau+b)+\beta_i j$ with $(\alpha_i,\beta_i)=(M+i,k_i)\gamma^{-1}\in\Z^2$, one has
\[
((M+i)\tau+k_i)/j=\alpha_i\gamma\tau+\beta_i,\qquad e(-1/j)=e(c\gamma\tau-a)=\tilde q^{\,c},
\]
and $\alpha_i=n+((d(M+i)-n)\bmod c)$ runs once over $n,\dots,n+c-1$, so the denominators multiply to $(\tilde q^ne(z/j);\tilde q)_\infty$. The only identity of products used is $\prod_{i=0}^{c-1}(yp^i;p^c)_\infty=(y;p)_\infty$, which holds also for $|p|>1$ with the convention of \cref{sec:A-setting}; so \eqref{A:prod} holds for the products at every $\tau\notin\R$.

\emph{Proof of \eqref{A:cont}.} Let $g\in\mathrm{SL}_2(\Z)$ and $m,n\in\Z$. We first continue $\Phi_S$. On $D_S=\C\smallsetminus\R_{\le0}$ the principal root $b=\sqrt T$ is holomorphic, with $\mathrm{Re}\,b>0$, and so is $x=i(Z+(1-T)/2)/b$. The integral in \eqref{A:fad} defines Faddeev's function for complex $b$ \cite[(15)]{FKV01}, \cite[(42)]{AK14}. On $\R+i\eta$ the integrand is holomorphic in $(x,b)$ and bounded by a constant times $e^{-(\mathrm{Re}(b+b^{-1})-2|\mathrm{Im}\,x|)|\mathrm{Re}\,w|}$, locally uniformly in $(x,b)$; so $\phi_b(x)$ is holomorphic and nowhere zero on the open set $U$ of those $(Z,T)\in\C\times D_S$ with $|\mathrm{Im}\,x|<\mathrm{Re}(b+b^{-1})/2$. On $U$ it equals the product $\Phi_S(Z;T)$ where $\mathrm{Im}\,T>0$ \cite[(21)]{FKV01}, \cite[(44)]{AK14}, and also where $\mathrm{Im}\,T<0$: the integral and the range of $\eta$ are unchanged by $b\mapsto b^{-1}$, and \cite[(21)]{FKV01} at $b^{-1}$, where $\mathrm{Im}\,b^{-2}>0$, gives $(e((Z+1)/T);e(1/T))_\infty/(e(Z-T);e(-T))_\infty$, which is $\Phi_S(Z;T)$ by the convention. At $T\notin\R$ the product satisfies $\Phi_S(Z+1;T)=\Phi_S(Z;T)/(1-e((Z+1)/T))$, as $(y;p)_\infty=(1-y)(yp;p)_\infty$ also for $|p|>1$. Since $\mathrm{Im}\,x=\mathrm{Re}(Z'\bar b)/|b|^2$ with $Z'=Z+(1-T)/2$, the slice of $U$ at $T$ is the strip $|\mathrm{Re}(Z'\bar b)|<(|b|^2+1)\mathrm{Re}\,b/2$, of width $|b|^2\mathrm{Re}\,b+\mathrm{Re}\,b$ in $\mathrm{Re}(Z'\bar b)$, and $Z\mapsto Z+1$ moves $\mathrm{Re}(Z'\bar b)$ by $\mathrm{Re}\,b$; so the open sets $U_k=\{(Z,T):(Z+k,T)\in U\}$, $k\in\Z$, cover $\C\times D_S$. On $U_k$ let $\Phi^{(k)}(Z;T)$ be $\phi_b(x)$ at $(Z+k,T)$ times $\prod_{i=1}^k(1-e((Z+i)/T))$ if $k\ge0$, and times $\prod_{i=k+1}^0(1-e((Z+i)/T))^{-1}$ if $k<0$. It is meromorphic on $U_k$, and by the difference equation it equals the product $\Phi_S$ where $T\notin\R$. As $T\notin\R$ on a dense open subset of $U_k\cap U_l$, $\Phi^{(k)}=\Phi^{(l)}$ on $U_k\cap U_l$; so the $\Phi^{(k)}$ define one meromorphic function on $\C\times D_S$, equal to the product $\Phi_S$ at $T\notin\R$. As $\phi_b$ has no zeros or poles, those of this function lie where some $1-e((Z+i)/T)$ vanishes, on the lines $Z\in\Z T+\Z$.

If $c_g>0$, \eqref{A:prod} for $g$ at $\tau\notin\R$ writes $\Phi_{g,m,n}(z;\tau)$ as the product of the $c_g$ functions $\Phi_S(z+(m+i)\tau+k_i;j_g(\tau))$ with $k_i\in\Z$. With $\Phi_S$ the function just constructed, each is meromorphic on $\C\times D_g$, as $(z,\tau)\mapsto(z+(m+i)\tau+k_i,j_g(\tau))$ is a bijective affine map of $\C\times D_g$ onto $\C\times D_S$; its zeros and poles lie where $z+(m+i)\tau+k_i\in\Z j_g(\tau)+\Z$, which is on lines $z\in\Z\tau+\Z$. If $c_g<0$, then $\delta g\delta$ has lower left entry $-c_g>0$, $-\tau\in D_{\delta g\delta}$ exactly when $\tau\in D_g$, and \eqref{A:refl} holds for the products at $\tau\notin\R$ by the convention; so, by the case $c_g>0$, $\Phi_{\delta g\delta,1-m,1-n}(z;-\tau)^{-1}$ continues $\Phi_{g,m,n}$ to $\C\times D_g$, with zeros and poles on the lines $z\in\Z\tau+\Z$. If $c_g=0$, then $D_g$ is empty when $d_g=-1$; when $d_g=1$, $\tilde q=q$ and $\Phi_{g,m,n}(z;\tau)=(q^me(z);q)_\infty/(q^ne(z);q)_\infty$ is a finite product of factors $(1-q^ie(z))^{\pm1}$, meromorphic on $\C^2$ with zeros and poles on lines $z\in\Z\tau+\Z$.

Then \eqref{A:fad} holds, as $\Phi_S=\phi_b(x)$ on $U$ and at real $T>0$ the condition on $x$ reads $-1<\mathrm{Re}\,Z<T$.

\begin{lemma}\label{lem:A-zeros}
For $M\in\Z$, $f_M$ is meromorphic on $\C$ and its zeros and poles are real. Every pole satisfies $cz/j+M\ge1$, with equality only if $c\mid M-1$, and every other pole has $cz/j+M\ge1+\min(1,1/j)$. Every zero satisfies $cz/j+M\le-1/j$.
\end{lemma}

\begin{proof}
First let $T>0$. By \eqref{A:fad}, $\Phi_S(\cdot;T)$ is holomorphic and nowhere zero on the strip $-1<\mathrm{Re}\,Z<T$, which is $|\mathrm{Im}\,x|<(b+b^{-1})/2$. By the product formula on $\HH$ and \eqref{A:cont}, $\Phi_S(Z+1;T)=\Phi_S(Z;T)/(1-e((Z+1)/T))$. For $\mathrm{Re}\,Z\ge0$ let $n\ge0$ be such that $-1<\mathrm{Re}\,Z-n\le0$; then $\Phi_S(Z)=\Phi_S(Z-n)\prod_{i=0}^{n-1}(1-e((Z-i)/T))^{-1}$, so $\Phi_S$ has no zeros there and its poles are among the real points $Z=i+pT$ with $0\le i\le n-1$ and $p\in\Z$, where $pT=Z-i>n-1-i\ge0$ gives $p\ge1$. Likewise, for $\mathrm{Re}\,Z\le-1$, $\Phi_S(Z)=\Phi_S(Z+n)\prod_{i=1}^n(1-e((Z+i)/T))$ with $-1<\mathrm{Re}\,Z+n\le0$ shows that $\Phi_S$ has no poles there and its zeros are among the points $Z=-kT-l$ with $k\ge0$, $l\ge1$. So every pole of $\Phi_S(\cdot;T)$ is a point $pT+r$ ($p\ge1$, $r\ge0$) and every zero a point $-kT-l$ ($k\ge0$, $l\ge1$), all real; this agrees with the list in \cite[\S2.1]{RW1}.

By \eqref{A:prod} with $n=0$ the zeros and poles of $f_M$ are among those of the factors $\Phi_S(z+s\tau+k_i;j)$, $s=M+i$, $0\le i\le c-1$. Let $\rho_s\in\{0,\dots,c-1\}$ be the residue of $ds$ modulo $c$, so that $c(s\tau+k_i)=sj-\rho_s$. A pole $z=pj+r-s\tau-k_i$ gives $cz/j+M=cp-i+(cr+\rho_s)/j\ge1$, as $p\ge1$ and $i\le c-1$; equality forces $p=1$, $i=c-1$, $r=0$ and $\rho_{M+c-1}=0$, that is $c\mid M-1$; otherwise $cp-i\ge2$ or $cr+\rho_s\ge1$. A zero $z=-kj-l-s\tau-k_i$ gives $cz/j+M=-ck-i-(cl-\rho_s)/j\le-1/j$, as $cl-\rho_s\ge1$.
\end{proof}

Since $c(a\tau+b)=aj-1$, \eqref{A:transl} and \cref{lem:A-zeros} show that for $M,n\in\Z$ the poles of $\Phi_{\gamma,M,n}(\cdot;\tau)=\Phi_{\gamma,M-na,0}(\cdot+n(a\tau+b);\tau)$ satisfy $cz/j+M\ge1+n/j$ and its zeros satisfy $cz/j+M\le(n-1)/j$.

\begin{lemma}\label{lem:A-bounds}
Let $T>0$.
\begin{enumerate}[label=(\alph*)]
\item There are $C,c_1>0$ and holomorphic $h$ on $\mathrm{Im}\,Z\ge1$ with $\Phi_S(Z;T)=e^{h(Z)}$ and $|h(Z)|\le C(1+|\mathrm{Re}\,Z|)e^{-c_1\mathrm{Im}\,Z}$.
\item For each $\delta>0$ there is $r_0$ such that $\frac12|\mathcal G(Z)|\le|\Phi_S(Z;T)|\le2|\mathcal G(Z)|$ for $\mathrm{Im}\,Z\le-1$, $|Z|\ge r_0$ and $\delta\le-\arg Z\le\pi-\delta$, where
\[
\mathcal G(Z)=\mu_S^{-2}e(Q_{S,0,0}(Z,T))(1-e(Z))/(1-e(Z/T)).
\]
\end{enumerate}
Consequently, for all $M,n\in\Z$ and real $t$, $\Phi_{\gamma,M,n}(z+t;\tau)\to1$ as $\mathrm{Im}\,z\to+\infty$, uniformly for $\mathrm{Re}\,z$ in a compact set and in closed sectors of the upper half plane; and for every compact set $X\subset\R$ there are $r_1$ and $C'$ such that, on the rays $z=x_0+re^{-i\pi/4}$ with $x_0\in X$, $|\Phi_{\gamma,M,n}(z;\tau)|\le\exp(-\pi cr^2/j+C'r)$ for $r\ge r_1$, and, if $X$ contains no pole of $\Phi_{\gamma,M,n}(\cdot;\tau)$, there is $C$ with $|\Phi_{\gamma,M,n}(z;\tau)|\le C\exp(-\pi cr^2/j+C'r)$ for all $r\ge0$.
\end{lemma}

\begin{proof}
(a) Let $Z'=Z+k$ with $k\in\Z$ and $|\mathrm{Re}\,Z'-(T-1)/2|\le1/2$, and put $x'=i(Z'+(1-T)/2)/b$; then $|\mathrm{Im}\,x'|\le1/(2b)$ and $\mathrm{Re}\,x'=-\mathrm{Im}\,Z/b$. On $w=u+i\eta$,
\[
|e^{-2ix'w}|=e^{2\eta\mathrm{Re}\,x'+2u\mathrm{Im}\,x'}\le e^{-2\eta\mathrm{Im}\,Z/b}e^{|u|/b},
\]
while $|\sinh(bw)\sinh(w/b)|$ is bounded below on the line and at least a constant times $e^{(b+b^{-1})|u|}$ for $|u|\ge1$. So $|\log\phi_b(x')|\le C_1e^{-2\eta\mathrm{Im}\,Z/b}$. By the relation
\[
\Phi_S(Z+1)=\Phi_S(Z)/(1-e((Z+1)/T)),
\]
$\Phi_S(Z)$ is $\Phi_S(Z')$ times $|k|$ factors $(1-e((Z+i)/T))^{\pm1}$, each with $|e((Z+i)/T)|=e^{-2\pi\mathrm{Im}\,Z/T}$, which is at most $e^{-2\pi/T}$, and $|\log(1-t)|\le|t|/(1-|t|)$. As $|k|\le|\mathrm{Re}\,Z|+|T-1|/2+1$, (a) holds with $c_1=\min(2\eta/b,2\pi/T)$.

(b) \Cref{prop:A-reflection} for $\gamma=S$ and $m=n=0$ gives $\Phi_{S,1,1}(Z)\Phi_S(-Z)=\mu_S^{-2}e(Q_{S,0,0}(Z,T))$, and $\Phi_{S,1,1}(Z)=\Phi_S(Z)(1-e(Z/T))/(1-e(Z))$ by \eqref{A:indexrel}; so $\Phi_S(Z)=\mathcal G(Z)/\Phi_S(-Z)$. Here $-Z$ lies in the sector $\delta\le\arg(-Z)\le\pi-\delta$, where $\Phi_S(-Z)\to1$ by (a).

For the consequence, \eqref{A:prod} writes $\Phi_{\gamma,M,n}(z;\tau)$ as a product of $c$ factors $\Phi_S(z+t_i;j)$ with real $t_i$, and (a) gives the first assertion. On the ray, put $Z=z+t_i$, so $\mathrm{Im}\,Z=-r/\sqrt2$ and $\mathrm{Re}\,Z=x_0+t_i+r/\sqrt2$; then $|\mu_S|=1$ and
\[
|e(Q_{S,0,0}(Z,j))|=\exp(\pi\,\mathrm{Im}\,Z\,(2\mathrm{Re}\,Z/j+1-1/j))=\exp(-\pi r^2/j+O(r)).
\] For $|\mathrm{Im}\,Z|\ge j\log2/(2\pi)$, $|(1-e(Z))/(1-e(Z/j))|\le2(1+e^{2\pi|\mathrm{Im}\,Z|})e^{-2\pi|\mathrm{Im}\,Z|/j}=e^{O(r)}$. The constants in $O(r)$ are uniform for $x_0\in X$. As $r\to\infty$, $-\arg Z\to\pi/4$ and $|Z|\to\infty$ uniformly for $x_0\in X$, so (b) with $\delta=\pi/8$ applies to every factor once $r\ge r_1$, and gives the first bound. For $0\le r\le r_1$ and $X$ free of poles, the points $z$ form a compact set on which $\Phi_{\gamma,M,n}(\cdot;\tau)$ is continuous, as its poles are real (\cref{lem:A-zeros} and the remark after it) and the ray meets $\R$ only at $x_0$; this gives $C$.
\end{proof}

For $\theta>0$ and $m\in\Z$ let $x_m=-(m+\theta)j/c$ and let $\Gamma_m=\Gamma_m^{(\theta)}$ be the path that comes in from infinity along the ray $x_m+re^{-i\pi/4}$ ($r$ from $+\infty$ to $0$) and then goes up the ray $x_m+iy$ ($y$ from $0$ to $+\infty$). In the coordinate $\zeta=cz/j+m$, $\Gamma_m$ crosses $\R$ at $\zeta=-\theta$, and $\Gamma_m^{(\theta)}+j=\Gamma_{m-c}^{(\theta)}$. For $\ell\in\Z$ and $w\in\C$ put
\[
K_m(z;w,\ell)=e\bigl((cz+jm)w/j+\ell(z+m\tau)\bigr),\qquad \alpha=cw/j+\ell,
\]
so that $|K_m(z;w,\ell)|=|e(\alpha z)|\,|K_m(0;w,\ell)|$ and
\[
K_{m+1}=q^\ell e(w)K_m,\qquad K_m(\cdot;w,\ell+1)=q^me(z)K_m(\cdot;w,\ell).
\]

\begin{proposition}[{Dimofte, Andersen--Kashaev, Garoufalidis--Kashaev--Zagier; see \cite[Theorem~3, first identity]{RW1}}]\label{prop:A-first}
Let $\tau=\tau_0$, so that $j=\ve$. For $\ell\in\Z$ and $\mathrm{Re}\,\alpha>0$ the integrals $\mathcal I(w,\ell)=\sum_{m=0}^{c-1}\int_{\Gamma_m}K_m(z;w,\ell)f_{m+1}(z)\,dz$ converge absolutely, do not depend on $\theta>0$, and
\[
\mathcal I(w,\ell)=\frac{\mu_\gamma^{-1}\sqrt\ve}{\Phi_{\gamma,\ell,1}(w;\tau_0)}.
\]
Moreover $\Phi_{\gamma,0,0}(\cdot;\tau_0)$ is holomorphic at $0$, with $\Phi_{\gamma,0,0}(0;\tau_0)=\mu_\gamma^{-1}\sqrt\ve$.
\end{proposition}

\begin{proof}
\emph{Convergence.} By \cref{lem:A-zeros} the poles of $f_{m+1}$ have $\zeta\ge0$, while $\Gamma_m$ crosses $\R$ at $\zeta=-\theta$; off $\R$ there are no singularities. On the vertical ray $|K_mf_{m+1}|\le Ce^{-2\pi\mathrm{Re}(\alpha)y}$ and on the tilted ray it is at most $C\exp(-\pi cr^2/j+C'r)$ (\cref{lem:A-bounds}), locally uniformly in $w$, so $\mathcal I$ is holomorphic on $\mathrm{Re}\,\alpha>0$. Moving $\Gamma_m$ to another $\theta'>0$ crosses no singularity, and the connecting segments far up and far down contribute integrals tending to $0$; so $\mathcal I$ does not depend on $\theta$. The $m$-th term depends only on $m$ modulo $c$: by \eqref{A:transl}, $f_{m+c+1}(z)=f_{m+1}(z+j)$, and $K_m(z+j)=K_{m+c}(z)e(\ell d)=K_{m+c}(z)$.

\emph{Three relations.} (1) $\mathcal I(w,\ell+1)=(1-q^\ell e(w))\mathcal I(w,\ell)$: by \eqref{A:indexrel}, $q^me(z)f_{m+1}=f_{m+1}-f_m$, so $\mathcal I(w,\ell+1)=\mathcal I(w,\ell)-\sum_m\int_{\Gamma_m}K_mf_m$; the integrals of $K_mf_m$ converge, as the poles of $f_m$ have $\zeta\ge1$; shifting $m$ by one (the term $m=-1$ equals the term $c-1$), using $K_{m+1}=q^\ell e(w)K_m$ and $\Gamma_{m+1}^{(\theta)}=\Gamma_m^{(\theta+1)}$ shows that the last sum is $q^\ell e(w)\mathcal I(w,\ell)$. (2) $(1-\tilde qe(w/j))\mathcal I(w+a\tau+b,\ell)=\mathcal I(w,\ell+a)$ where both sides converge: put $K'_m=K_m(\cdot;w,\ell+a)$; from $c(a\tau+b)=aj-1$, $K_m(z;w+a\tau+b,\ell)=K'_m(z)e(-z/j)$, so the difference $\mathcal I(w,\ell+a)-\mathcal I(w+a\tau+b,\ell)$ is $\sum_m\int_{\Gamma_m}K'_m(z)(1-e(-z/j))f_{m+1}(z)\,dz$, and $(1-e(-z/j))f_{m+1}(z)=-e(-z/j)\Phi_{\gamma,m+1,1}(z)=-e(-z/j)f_{m+1-a}(z+a\tau+b)$ by \eqref{A:indexrel} and \eqref{A:transl}. Substituting $z=\zeta'-a\tau-b$, with $K'_m(\zeta'-a\tau-b)=e(w/j)K'_{m-a}(\zeta')$, $e(-z/j)=\tilde qe(-\zeta'/j)$ and $\Gamma_m^{(\theta)}+a\tau+b=\Gamma_{m-a}^{(\theta+1/j)}$, the sum becomes $-\tilde qe(w/j)\mathcal I(w+a\tau+b,\ell)$. (3) $\mathcal I(w+j,\ell)=\mathcal I(w,\ell+c)$, since $K_m(z;w+j,\ell)=K_m(z;w,\ell+c)$.

The function $J(w,\ell)=\mu_\gamma^{-1}\sqrt j/\Phi_{\gamma,\ell,1}(w)$ satisfies the same three relations, by \eqref{A:indexrel} and \eqref{A:transl}. So $\mathcal R(w,\ell)=\mathcal I(w,\ell)/J(w,\ell)$ is meromorphic on $H_\ell=\{\mathrm{Re}(cw/j+\ell)>0\}$, with $\mathcal R(\cdot,\ell+1)=\mathcal R(\cdot,\ell)$ on $H_\ell\subset H_{\ell+1}$; as $\bigcup_\ell H_\ell=\C$, these define one meromorphic function $\mathcal R$ on $\C$, with periods $j$ and $a\tau+b$ by (2) and (3). These periods are real with irrational ratio $\gamma\tau$, so they generate a dense subgroup of $\R$; at a point $w_0$ where $\mathcal R$ is holomorphic, $\mathcal R(w_0+t)=\mathcal R(w_0)$ for a dense set of small real $t$, hence $\mathcal R'(w_0)=0$, and $\mathcal R$ is constant.

\emph{The constant.} Fix $w_0$ with $\mathrm{Re}\,\alpha>0$ and let $w=w_0+iW$, $W\to+\infty$. By \cref{lem:A-bounds}, $J\to\mu_\gamma^{-1}\sqrt j$. Move each $\Gamma_m$ to the right, to cross $\R$ at $\zeta=\sigma$ with $0<\sigma<\min(1,1/j)$. By \cref{lem:A-zeros} the only pole of $f_{m+1}$ with $-\theta<\zeta\le\sigma$, $0\le m\le c-1$, is $z=0$ for $m=0$, where $f_1(z)=\Phi_{\gamma,0,0}(z)/(1-e(z))$; so, once $\Phi_{\gamma,0,0}$ is known to be holomorphic at $0$, $\mathcal I=\Phi_{\gamma,0,0}(0;\tau)+\sum_m\int_{\Gamma'_m}K_mf_{m+1}$. The connecting segments far down have $x_0$ in a compact interval containing this pole, and their integrals tend to $0$ by the first bound of \cref{lem:A-bounds}. On $\Gamma'_m$, $\mathrm{Re}(cz/j+m)\ge\sigma$, so $|K_m(z;w_0+iW,\ell)|\le e^{-2\pi W\sigma}|K_m(z;w_0,\ell)|$, and these integrals tend to $0$. Hence $\mathcal R=\Phi_{\gamma,0,0}(0;\tau)/(\mu_\gamma^{-1}\sqrt j)$.

\emph{The value $\Phi_{\gamma,0,0}(0;\tau)$.} By \eqref{A:prod}, $\Phi_{\gamma,0,0}(z;\tau')=\prod_i\Phi_S(z+i\tau'+\lfloor di/c\rfloor;c\tau'+d)$. By \eqref{A:fad}, as $-1<0<j$, the factor $i=0$ is holomorphic and nonzero in $(z,\tau')$ near $(0,\tau)$. For $1\le i\le c-1$ the point $(i\tau+\lfloor di/c\rfloor,j)$ lies on none of the lines $Z\in\Z T+\Z$, as $i\tau+\lfloor di/c\rfloor\in\Z j+\Z$ would force $c\mid i$, $\tau$ being irrational; so, by \eqref{A:cont}, this factor too is holomorphic and nonzero in $(z,\tau')$ near $(0,\tau)$. So $\tau'\mapsto\Phi_{\gamma,0,0}(0;\tau')$ is holomorphic on a disc around $\tau$. On its part in $\HH$ it equals $\lim_{z\to0}(e(z);q')_\infty/(e(z/j');\tilde q')_\infty=j'(q';q')_\infty/(\tilde q';\tilde q')_\infty=\mu_\gamma^{-1}\sqrt{j'}\,e((\gamma\tau'-\tau')/24)$, with $q'=e(\tau')$, $j'=c\tau'+d$, by $\eta(\gamma\tau')=\mu_\gamma\sqrt{j'}\eta(\tau')$ and $\eta=q^{1/24}(q;q)_\infty$. The right side is holomorphic on the disc, so the identity holds at $\tau=\tau_0$, where $\gamma\tau_0=\tau_0$, and $\mathcal R=1$.
\end{proof}

From now on $\gamma$ is hyperbolic with $c>0$ and trace $N+2$, $\tau=\tau_0$ is its attracting fixed point, so that $j=\ve>1$, $\tilde q=q$ and $a\tau_0+b=\ve\tau_0$; put $\Delta=1-\ve^{-1}$ and, for $x\in\Z^2$, $\varphi(x)=cz_x/\ve+x_1$.

\begin{lemma}\label{lem:A-book}
\begin{enumerate}[label=(L\arabic*),ref=L\arabic*]
\item\label{F1} $\varphi(x)=\Delta(x_1(d-1)-cx_2)/N$. If $x\in\Lambda$, then $x=p(\gamma^{-1}-I)$ with $p\in\Z^2$, $z_x=p_1\tau_0+p_2$, and $\varphi(x)=\kappa_x\Delta$ with $\kappa_x=p_1d-p_2c$, which takes every integer value on $\Lambda$. With $g=\gcd(c,d-1)$, $g\mid N$ and $\varphi(\Z^2)=(g\Delta/N)\Z$.
\item\label{F2} For $x,u\in\Z^2$, $cz_xz_u/\ve+x_1z_u+u_1(z_x+x_1\tau_0)=\omega(x\gamma-x,u)/N-x_1u_2$; so its image under $e$ is $\br{x;u}_\gamma$.
\item\label{F3} For $x\in\Lambda$, $f_{x_1}$ is holomorphic at $z_x$, and $\mu_\gamma f_{x_1}(z_x)$ is $\ve^{1/2}$ if $\kappa_x\le0$ and $\ve^{-1/2}$ if $\kappa_x\ge1$.
\item\label{F4} Let $\theta\in(0,1]$ with $-\theta,\Delta-\theta\notin\varphi(\Z^2)$. Then
\[
X_\theta=\{x\in\Z^2:0\le x_1\le c-1,\ -\theta<\varphi(x)<\Delta-\theta\}
\]
meets every class of $G$ exactly once, and its element in $\Lambda$ has $\kappa_x\le0$.
\item\label{F5} For $u\notin\Lambda$ and $\lambda\in\Lambda$, $f_{u_1+\lambda_1}(z_{u+\lambda})=f_{u_1}(z_u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\eqref{F1} Put $p=x(\gamma^{-1}-I)^{-1}\in\Q^2$. Since $\gamma^{-1}(\tau_0,1)^{\mathsf T}=\ve^{-1}(\tau_0,1)^{\mathsf T}$, $z_x=p_1\tau_0+p_2$. With $c\tau_0=\ve-d$, $cz_x/\ve=p_1-\kappa/\ve$ for $\kappa=p_1d-p_2c$, and $x_1=p_1(d-1)-p_2c=\kappa-p_1$; so $\varphi(x)=\kappa\Delta$. As $(\gamma^{-1}-I)^{-1}\gamma^{-1}=(I-\gamma)^{-1}=(\gamma^{-1}-I)/N$, $\kappa=(p\gamma^{-1})_1=(x_1(d-1)-x_2c)/N$. Since $\Lambda=\Z^2(\gamma-I)=\Z^2(\gamma^{-1}-I)$, $x\in\Lambda$ if and only if $p\in\Z^2$, and then $\kappa$ runs over $\Z$ as $\gcd(c,d)=1$. The values $x_1(d-1)-cx_2$ form $g\Z$, and $g\mid N=a+d-2$ because $d\equiv1$ and so $a\equiv1$ modulo $g$.

\eqref{F2} Put $X=x_1\tau_0+x_2$, $U=u_1\tau_0+u_2$ and $s=\ve^{-1}-1$, so that $\ve s^2=N$ and $1/s=-(\ve-1)/N$. The left side is $[cXU-(\ve-1)(x_1U+u_1X)]/N+u_1x_1\tau_0$. With $\ve-1=c\tau_0+d-1$ and $c\tau_0^2=(a-d)\tau_0+b$ the bracket is
\[
-Nx_1u_1\tau_0-bx_1u_1+cx_2u_2-(d-1)(x_1u_2+x_2u_1),
\]
and $\omega(x\gamma-x,u)=(a-1)x_1u_2+cx_2u_2-bx_1u_1-(d-1)x_2u_1$; the difference is $-(a+d-2)x_1u_2/N=-x_1u_2$.

\eqref{F3} By \eqref{A:transl}, $\Phi_{\gamma,M,0}(z+p_1\tau_0+p_2)=\Phi_{\gamma,M+p_1,p_1d-p_2c}(z)$; with $M=x_1=\kappa_x-p_1$ this is $\Phi_{\gamma,\kappa,\kappa}(z)$, $\kappa=\kappa_x$. By \eqref{A:indexrel} (here $\tilde q=q$, $j=\ve$), $\Phi_{\gamma,\kappa,\kappa}(z)=\Phi_{\gamma,0,0}(z)\prod_{i=0}^{\kappa-1}\frac{1-q^ie(z/\ve)}{1-q^ie(z)}$ for $\kappa\ge0$ and $\Phi_{\gamma,0,0}(z)\prod_{i=\kappa}^{-1}\frac{1-q^ie(z)}{1-q^ie(z/\ve)}$ for $\kappa<0$. As $z\to0$ each factor with $i\neq0$ tends to $1$, the factor $i=0$ (present only for $\kappa\ge1$) tends to $1/\ve$, and $\Phi_{\gamma,0,0}(0;\tau_0)=\mu_\gamma^{-1}\sqrt\ve$ by \cref{prop:A-first}.

\eqref{F4} Write $n(x)=x_1(d-1)-cx_2$; then $x\in X_\theta$ if and only if $0\le x_1<c$ and $n(x)$ lies in the open interval $(-N\theta/\Delta,N-N\theta/\Delta)$ of length $N$, whose end points are not in $g\Z$. For each $n\in g\Z$ the equation $n(x)=n$ has exactly $g$ solutions with $0\le x_1<c$, and the interval contains $N/g$ elements of $g\Z$; so $|X_\theta|=N=|G|$. If $x,y\in X_\theta$ and $x-y\in\Lambda$, then $\varphi(x-y)\in\Delta\Z\cap(-\Delta,\Delta)=\{0\}$, so $x-y=te_0$ with $e_0=(c,d-1)/g$; as $e_0=(0,1/g)(\gamma-I)$, $te_0\in\Lambda$ forces $g\mid t$, so $c\mid x_1-y_1$, and $|x_1-y_1|<c$ gives $x=y$. The element in $\Lambda$ has $\kappa_x\Delta<\Delta-\theta$, so $\kappa_x\le0$.

\eqref{F5} Write $\lambda=p(\gamma^{-1}-I)$ and $\kappa=p_1d-p_2c$; then $z_{u+\lambda}=z_u+p_1\tau_0+p_2$, and by \eqref{A:transl} $f_{u_1+\lambda_1}(z_u+p_1\tau_0+p_2)=\Phi_{\gamma,u_1+\kappa,\kappa}(z_u)$, which is $\Phi_{\gamma,u_1,0}(z_u)$ by \eqref{A:index}: its hypothesis holds as $q^{u_1}e(z_u)=e(z_u/\ve)$, and $z_u\notin\Z\tau_0+\Z$.
\end{proof}

By \cref{lem:A-book}, $\br{x;u}_\gamma$ is $\Lambda$-periodic in $x$ (by \eqref{F1} and \eqref{F2}) and in $u$: for $\lambda=p(\gamma-I)$, $\br{x;\lambda}_\gamma=e(\det(\gamma-I)\,\omega(x,p)/N)=1$.

\begin{proposition}\label{prop:A-six}
\eqref{eq:A-six} holds for every $u\in\Z^2$.
\end{proposition}

\begin{proof}
Both sides depend only on the class of $u$. Choose the representative $u$ with $\varphi(u)\in(-\Delta,0]$ (possible by \eqref{F1}), and put $w=z_u$, $\ell=u_1+1$, so that $\alpha=\varphi(u)+1\in(1/\ve,1]$. Choose $\theta$ as in \eqref{F4}, let $\Gamma_m$ be the paths for this $\theta$, $\delta=(\ve-1)/c$, $K_m=K_m(\cdot;w,\ell)$, $\Xi_m(z)=e(z/\ve)-q^me(z)$ and $R_m=K_mf_m/\Xi_m$.

\emph{Telescoping.} For $m\in\Z$ put $m'=m+1-a$ and $s=a\tau_0+b$. Then
\[
R_m(z)-R_{m'}(z+s)=K_m(z)f_{m+1}(z).
\]
Indeed $f_{m'}(z+s)=\Phi_{\gamma,m+1,1}(z)$ by \eqref{A:transl}; $(z+s)/\ve=z/\ve+\tau_0$ and $q^{m'}e(z+s)=q^{m+1}e(z)$, so $\Xi_{m'}(z+s)=q\,\Xi_m(z)$; and $cs+\ve m'=\ve(m+1)-1$, $s+m'\tau_0\equiv(m+1)\tau_0\pmod\Z$ give $K_{m'}(z+s)=K_m(z)e(w-w/\ve+\ell\tau_0)=qK_m(z)$, because $w(1-\ve^{-1})=-(u_1\tau_0+u_2)$. Hence $R_{m'}(z+s)=K_m\Phi_{\gamma,m+1,1}/\Xi_m$, and by \eqref{A:indexrel} $f_m-\Phi_{\gamma,m+1,1}=\Xi_mf_{m+1}$.

\emph{Integrability.} In the coordinate $\zeta=cz/\ve+m$, $\Gamma_m$ and $\Gamma_m+\delta$ cross $\R$ at $-\theta$ and $\Delta-\theta$. The poles of $f_m$ have $\zeta\ge1$ (\cref{lem:A-zeros}); the zeros of $\Xi_m$ are the simple zeros $z_x$, $x=(m,k)$, $k\in\Z$, at $\zeta=\varphi(x)$, none on the two paths. At the top, $|K_m|=Ce^{-2\pi\alpha y}$, $|\Xi_m|\ge\frac12e^{-2\pi y/\ve}$ for large $y$, and $f_m\to1$, so $R_m$ decays like $e^{-2\pi(\alpha-1/\ve)y}$; on the tilted ray $|\Xi_m|\ge\frac12|e(z)|$, $|K_m|=e^{O(r)}$ and $f_m$ is Gaussian (\cref{lem:A-bounds}). So all integrals below converge and the connecting segments contribute $o(1)$.

\emph{Residues.} Integrating the telescoping identity over $\Gamma_m$, with $\Gamma_m+s=\Gamma_{m'}+\delta$, $R_{m+c}(z)=R_m(z+\ve)$ and $\Gamma_{m+c}+\ve=\Gamma_m$, and as $m'$ runs over a residue system modulo $c$ with $m$,
\[
\sum_{m=0}^{c-1}\int_{\Gamma_m}K_mf_{m+1}=\sum_{m=0}^{c-1}\Bigl(\int_{\Gamma_m}R_m-\int_{\Gamma_m+\delta}R_m\Bigr)=-2\pi i\sum_{x\in X_\theta}\mathrm{Res}_{z_x}R_{x_1},
\]
by the residue theorem between $\Gamma_m$ and $\Gamma_m+\delta$, where $f_m$ is holomorphic (at $z_x$ with $x\in\Lambda$ by \eqref{F3}). Here $\mathrm{Res}_{z_x}R_{x_1}=K_{x_1}(z_x)f_{x_1}(z_x)/(2\pi ie(z_x/\ve)(\ve^{-1}-1))$, and as $z_x/\ve-z_x-x_1\tau_0\in\Z$, $K_{x_1}(z_x)/e(z_x/\ve)=\br{x;u}_\gamma$ by \eqref{F2}. By \eqref{F3}, \eqref{F4} and the definition, $\mu_\gamma f_{x_1}(z_x)=F^+_\gamma(x)$ for $x\in X_\theta$. With \eqref{F4} and \eqref{F5} the left side is $\mu_\gamma^{-1}\frac{\ve}{\ve-1}\sum_{x\in G}\br{x;u}_\gamma F^+_\gamma(x)$.

\emph{Evaluation.} By \cref{prop:A-first} at $\tau_0$ the left side is $\mu_\gamma^{-1}\sqrt\ve/\Phi_{\gamma,u_1+1,1}(z_u;\tau_0)$. If $u\notin\Lambda$, $\Phi_{\gamma,u_1+1,1}(z_u)=\Phi_{\gamma,u_1,0}(z_u)=\mu_\gamma^{-1}F^-_\gamma(u)$ by \eqref{A:index} with $k=1$. If $u\in\Lambda$, then $\varphi(u)=0$, so $\kappa_u=0$, and as in \eqref{F3} $\Phi_{\gamma,u_1+1,1}(z_u)=\Phi_{\gamma,1,1}(0)=\mu_\gamma^{-1}\ve^{-1/2}=\mu_\gamma^{-1}F^-_\gamma(0)$. So $\sum_x\br{x;u}_\gamma F^+_\gamma(x)=\mu_\gamma(\ve-1)\ve^{-1/2}/F^-_\gamma(u)=\mu_\gamma\sqrt N/F^-_\gamma(u)$.
\end{proof}

\begin{proposition}[{Dimofte, Andersen--Kashaev, Garoufalidis--Kashaev--Zagier; see \cite[Theorem~3, second identity]{RW1}}]\label{prop:A-second}
Let $y\in\R$ and $p\in\Z$ with $B=cy/j+p\in(-1/j,1)$, and let $0<\theta<B+1/j$. For $\ell\in\Z$ and $w\in\C$ with
\begin{equation}\label{eq:A-window}
\mathrm{Re}\,\alpha>0\quad\text{and}\quad\mathrm{Re}\,\alpha-\mathrm{Im}\,\alpha<1-B
\end{equation}
the integrals $\mathcal I_2(w,\ell)=\sum_{m=0}^{c-1}\int_{\Gamma_m}K_m(z;w,\ell)f_{m+1}(z)/\Phi_{\gamma,m+p,0}(z+y)\,dz$ converge absolutely, do not depend on $\theta\in(0,B+1/j)$, and
\[
\mathcal I_2(w,\ell)=\mu_\gamma^{-1}\sqrt\ve\,\frac{\Phi_{\gamma,p+\ell,0}(w+y)}{\Phi_{\gamma,p,0}(y)\,\Phi_{\gamma,\ell,1}(w)}.
\]
\end{proposition}

For real $w$, \eqref{eq:A-window} reads $0<\alpha<1-B$.

\begin{proof}
For $h\in\Z$ put $K^h_m=K_me(hz/j)$, $\tilde\alpha=\alpha+h/j$,
\[
T^{\ell,h}_m=K^h_m(z;w,\ell)f_{m+1}(z)/\Phi_{\gamma,m+p,0}(z+y),\qquad\mathcal I_2(w,\ell,h)=\sum_m\int_{\Gamma_m}T^{\ell,h}_m,
\]
and let $\Omega_{\ell,h}$ be the set of $w$ with $\mathrm{Re}\,\tilde\alpha>0$ and $\mathrm{Re}\,\tilde\alpha-\mathrm{Im}\,\tilde\alpha<1-B$. Put also $V^{\ell,h}_m=K^h_mf_m/\Phi_{\gamma,m+p,0}(z+y)$ and $U^{\ell,h}_m=K^h_mf_{m+1}/\Phi_{\gamma,m+p,-1}(z+y)$. We use $\zeta=cz/j+m$ in the $m$-th term.

\emph{Singularities and growth.} By the remark after \cref{lem:A-zeros}, in the $m$-th term $f_{m+1}$ has its poles at $\zeta\ge0$, $f_m$ at $\zeta\ge1$, and $\Phi_{\gamma,m+p,n}(z+y)$ its zeros at $\zeta\le-B+(n-1)/j$; all singularities are real. At the top, every $\Phi_{\gamma,M,n}(z+t)$ tends to $1$ (\cref{lem:A-bounds}), and $|K^h_m(z)|=|K^h_m(\mathrm{Re}\,z)|e^{-2\pi\mathrm{Re}(\tilde\alpha)\mathrm{Im}\,z}$ on a vertical line. At the bottom, on a ray $z=x_0+re^{-i\pi/4}$, \cref{prop:A-reflection} gives
\[
\Phi_{\gamma,M,n}(Z)=\mu_\gamma^{-2}(-1)^{M+n}e(Q_{\gamma,M-1,n-1}(Z,\tau))/\Phi_{\gamma,1-M,1-n}(-Z),
\]
the last factor tends to $1$, and $e(Q_{\gamma,m,n}(Z,\tau))$ equals $e(-cZ^2/2j-(m+\frac12)Z+(n+\frac12)Z/j)$ times a constant; so for integers $m_1,n_1,m_2,n_2$ and real $y$,
\[
\Phi_{\gamma,m_1,n_1}(z)/\Phi_{\gamma,m_2,n_2}(z+y)=C'e(\lambda z)(1+o(1)),\qquad\lambda=cy/j+m_2-m_1+(n_1-n_2)/j,
\]
with $C'\neq0$, while $|e(\kappa z)|=|e(\kappa x_0)|\exp(2\pi r(\mathrm{Re}\,\kappa-\mathrm{Im}\,\kappa)/\sqrt2)$ on the ray. Hence: $T$ has numerator poles at $\zeta\ge0$ and denominator zeros at $\zeta\le-B-1/j$, and converges at the top if and only if $\mathrm{Re}\,\tilde\alpha>0$ and at the bottom if and only if $\mathrm{Re}\,\tilde\alpha-\mathrm{Im}\,\tilde\alpha<1-B$ ($\lambda=B-1$); $V$ has poles at $\zeta\ge1$ and $\zeta\le-B-1/j$, and converges if and only if $\mathrm{Re}\,\tilde\alpha>0$ and $\mathrm{Re}\,\tilde\alpha-\mathrm{Im}\,\tilde\alpha<-B$ ($\lambda=B$); $U$ has poles at $\zeta\ge0$ and $\zeta\le-B-2/j$, and converges if and only if $\mathrm{Re}\,\tilde\alpha>0$ and $\mathrm{Re}\,\tilde\alpha-\mathrm{Im}\,\tilde\alpha<1-B-1/j$ ($\lambda=B-1+1/j$). So on $\Gamma_m$, which crosses $\R$ at $-\theta\in(-B-1/j,0)$, the $T$-integrals converge absolutely and locally uniformly on $\Omega_{\ell,h}$; moving the crossing point within $(-B-1/j,0)$ crosses no singularity, so $\mathcal I_2$ does not depend on $\theta$; and, as in \cref{prop:A-first}, the $m$-th term depends only on $m$ modulo $c$.

\emph{The $\ell$-relation:} $(1-q^{\ell+p}e(w+y))\mathcal I_2(w,\ell+1,h)=(1-q^\ell e(w))\mathcal I_2(w,\ell,h)$ on $\Omega_{\ell,h}\cap\Omega_{\ell+1,h}$. From $K^h_m(\cdot;w,\ell+1)=q^me(z)K^h_m(\cdot;w,\ell)$, $K^h_{m+1}=q^\ell e(w)K^h_m$, $f_m=(1-q^me(z))f_{m+1}$ and $1/\Phi_{\gamma,M+1,0}(Z)=(1-q^Me(Z))/\Phi_{\gamma,M,0}(Z)$ one gets pointwise
\[
(1-q^{\ell+p}e(w+y))T^{\ell+1,h}_m-(1-q^\ell e(w))T^{\ell,h}_m=V^{\ell,h}_{m+1}-V^{\ell,h}_m.
\] Summing and integrating, $\sum_m\int_{\Gamma_m}V_{m+1}=\sum_m\int_{\Gamma_{m-1}}V_m$, and $\Gamma^{(\theta)}_{m-1}=\Gamma^{(\theta-1)}_m$ crosses at $1-\theta$. Both $-\theta$ and $1-\theta$ lie in $V$'s pole-free window $(-B-1/j,1)$, and $V$ converges on $\Omega_{\ell,h}\cap\Omega_{\ell+1,h}$, whose second condition $\mathrm{Re}(\tilde\alpha+1)-\mathrm{Im}\,\tilde\alpha<1-B$ is exactly $V$'s bottom condition; so the $V$-terms cancel.

\emph{The $h$-relation:} $(1-\tilde q^{-h}e(w/j))\mathcal I_2(w,\ell,h)=(1-\tilde q^{-h-1}e((w+y)/j))\mathcal I_2(w,\ell,h+1)$ on $\Omega_{\ell,h}\cap\Omega_{\ell,h+1}$, whose condition $\mathrm{Re}\,\tilde\alpha-\mathrm{Im}\,\tilde\alpha<1-B-1/j$ is $U$'s bottom condition. Put $s=a\tau+b$. Pointwise, the difference of the two integrands is
\[
T^h_m(1-e(z/j))-\tilde q^{-h}e(w/j)T^h_m(1-\tilde q^{-1}e((z+y)/j)).
\]
By \eqref{A:indexrel}, $T^h_m(1-\tilde q^{-1}e((z+y)/j))=U^h_m$, and by \eqref{A:transl}
\[
T^h_m(1-e(z/j))=\frac{K^h_m\Phi_{\gamma,m+1,1}(z)}{\Phi_{\gamma,m+p,0}(z+y)}=\frac{K^h_m(z)f_{m-a+1}(z+s)}{\Phi_{\gamma,m-a+p,-1}(z+s+y)};
\]
and $K^h_{m-a}(z+s)=K^h_m(z)e(-w/j)\tilde q^{\,h}$. So the difference is $\tilde q^{-h}e(w/j)[U^h_{m-a}(z+s)-U^h_m(z)]$. As $\Gamma^{(\theta)}_m+s=\Gamma^{(\theta+1/j)}_{m-a}$, and the crossings $-\theta$ and $-\theta-1/j$ both lie in $U$'s pole-free window $(-B-2/j,0)$ because $\theta<B+1/j$, the $U$-terms cancel.

\emph{The right side.} $J(w,\ell,h)=\mu_\gamma^{-1}\sqrt\ve\Phi_{\gamma,p+\ell,-h}(w+y)/(\Phi_{\gamma,p,0}(y)\Phi_{\gamma,\ell,1-h}(w))$ satisfies the same two relations, by \eqref{A:indexrel}. Both $\mathcal I_2$ and $J$ satisfy $F(w+j,\ell,h)=F(w,\ell+c,h)$ and $F(w+s,\ell,h)=F(w,\ell+a,h-1)$: for $\mathcal I_2$ because $K^h_m(z;w+j,\ell)=K^h_m(z;w,\ell+c)$ and $K^h_m(z;w+s,\ell)=K^{h-1}_m(z;w,\ell+a)$, for $J$ by \eqref{A:transl}; and the regions correspond.

\emph{Gluing and constancy.} $\mathcal R(\cdot;\ell,h)=\mathcal I_2/J$ is meromorphic on the convex set $\Omega_{\ell,h}$. At height $\mathrm{Im}\,w=\eta$ the slice of $\Omega_{\ell,h}$ is $0<\mathrm{Re}\,\tilde\alpha<1-B+c\eta/j$, of unbounded length as $\eta\to\infty$; so finitely many $\Omega_{\ell,h}$ share an open set high up, where the two relations hold. Hence any two $\mathcal R(\cdot;\ell,h)$ agree on the (convex) intersection of their domains, and they define one meromorphic $\mathcal R$ on $D=\bigcup_{\ell,h}\Omega_{\ell,h}$, which is connected, as any two of the $\Omega_{\ell,h}$ meet, and invariant under $w\mapsto w\pm j$, $w\mapsto w\pm s$, with $\mathcal R(w+j)=\mathcal R(w+s)=\mathcal R(w)$. As in \cref{prop:A-first}, $\mathcal R$ is constant.

\emph{The constant.} Take $h=0$ and $w=w_0+iW$ with $w_0\in\Omega_{\ell,0}$, $W\to+\infty$. Then $J\to\mu_\gamma^{-1}\sqrt\ve/\Phi_{\gamma,p,0}(y)$, finite and nonzero because the zeros of $\Phi_{\gamma,p,0}(\cdot)$ at $y$ would need $B\le-1/j$ and its poles $B\ge1$. Moving each $\Gamma_m$ to the crossing $\sigma\in(0,\min(1,1/j))$ crosses only the pole $z=0$ of $f_1$ ($m=0$), where $1/\Phi_{\gamma,p,0}(z+y)$ is holomorphic; so $\mathcal I_2=\Phi_{\gamma,0,0}(0;\tau)/\Phi_{\gamma,p,0}(y)+o(1)$ as in \cref{prop:A-first}, and the value of $\Phi_{\gamma,0,0}(0;\tau)$ there gives $\mathcal R=1$.
\end{proof}

Return to the attracting fixed point $\tau_0$. Call $(u,v)\in G\times G$ \emph{good for $\gamma$} if $\varphi(u),\varphi(v)\notin\Delta\Z$ and $\{\varphi(u)/\Delta\}+\{\varphi(v)/\Delta\}<1$, where $\{\cdot\}$ is the fractional part; this is well defined since $\varphi(\Lambda)=\Delta\Z$. For a good pair, $u$, $v$ and $u+v$ are not in $\Lambda$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:A-good}
\eqref{eq:A-sevenid} holds for every pair $(u,v)$ that is good for $\gamma$.
\end{proposition}

\begin{proof}
Take representatives with $A=\varphi(u)\in(-\Delta,0)$ and $B_v=\varphi(v)\in(0,\Delta)$; goodness says $A+B_v<0$. Put $w=z_u$, $\ell=u_1+1$ (so $\alpha=A+1\in(1/\ve,1-B_v)$), $y=z_v$, $p=v_1$ (so $cy/\ve+p=B_v$), $s=a\tau_0+b$, $K_m=K_m(\cdot;w,\ell)$, $\Xi_m(z)=e(z/\ve)-q^me(z)$ and $R_m=K_mf_m/(\Phi_{\gamma,m+p,0}(\cdot+y)\,\Xi_m)$. Fix $\theta\in(0,B_v)$ with $-\theta,\Delta-\theta\notin\varphi(\Z^2)$.

\emph{Telescoping.} With $m'=m+1-a$,
\[
R_m(z)-R_{m'}(z+s)=(1-e(y/\ve))K_m(z)f_{m+1}(z)/\Phi_{\gamma,m+p,1}(z+y).
\]
As in \cref{prop:A-six}, $K_{m'}(z+s)=qK_m(z)$ and $\Xi_{m'}(z+s)=q\,\Xi_m(z)$; also $f_{m'}(z+s)=(1-e(z/\ve))f_{m+1}(z)$, and $\Phi_{\gamma,m'+p,0}(z+s+y)=(1-e((z+y)/\ve))\Phi_{\gamma,m+p+1,0}(z+y)$. Write $X=q^me(z)$ and $Y=e(y/\ve)=q^pe(y)$ (as $z_v/\ve-z_v-v_1\tau_0=v_2$). With $\Phi'=\Phi_{\gamma,m+p+1,0}(z+y)$, the difference is $K_mf_{m+1}/(\Phi'\,\Xi_m)$ times
\[
\frac{1-X}{1-XY}-\frac{1-e(z/\ve)}{1-e(z/\ve)Y}=\frac{\Xi_m(1-Y)}{(1-XY)(1-e(z/\ve)Y)},
\]
and $\Phi'(1-XY)(1-e(z/\ve)Y)=\Phi_{\gamma,m+p,1}(z+y)$ by \eqref{A:indexrel}.

\emph{The second identity applies.} By \eqref{A:transl}, $\Phi_{\gamma,m+p,1}(z+y)=\Phi_{\gamma,m+p',0}(z+y')$ with $y'=y+s$, $p'=p-a$, and $B'=cy'/\ve+p'=B_v-1/\ve\in(-1/\ve,1)$; the condition $\theta<B'+1/\ve=B_v$ holds, and $0<\alpha<1-B_v<1-B'$. So by \cref{prop:A-second}, $\sum_m\int_{\Gamma_m}K_mf_{m+1}/\Phi_{\gamma,m+p,1}(\cdot+y)=\mu_\gamma^{-1}\sqrt\ve\,\Phi_{\gamma,p'+\ell,0}(w+y')/(\Phi_{\gamma,p',0}(y')\Phi_{\gamma,\ell,1}(w))$.

\emph{Integrability.} In $\zeta=cz/\ve+m$: $f_m$ has its poles at $\zeta\ge1$, $\Phi_{\gamma,m+p,0}(z+y)$ its zeros at $\zeta\le-B_v-1/\ve$, and $\Xi_m$ its simple zeros at $\zeta=\varphi(x)$, $x=(m,k)$. The paths $\Gamma_m$ and $\Gamma_m+\delta$ cross at $-\theta$ and $\Delta-\theta$, inside $(-B_v-1/\ve,1)$ and off $\varphi(\Z^2)$. At the top $R_m$ decays as $\alpha>1/\ve$; at the bottom $f_m/\Phi_{\gamma,m+p,0}(z+y)$ is a constant times $e(B_vz)(1+o(1))$ and $|\Xi_m|\ge\frac12|e(z)|$, so $R_m$ decays as $\alpha+B_v<1$.

\emph{Residues.} As in \cref{prop:A-six},
\[
(1-Y)\sum_m\int_{\Gamma_m}K_mf_{m+1}/\Phi_{\gamma,m+p,1}(\cdot+y)=-2\pi i\sum_{x\in X_\theta}\mathrm{Res}_{z_x}R_{x_1},
\]
and $\mathrm{Res}_{z_x}R_{x_1}=\br{x;u}_\gamma f_{x_1}(z_x)/(2\pi i(\ve^{-1}-1)\Phi_{\gamma,x_1+v_1,0}(z_{x+v}))$, as $z_x+z_v=z_{x+v}$. If $x\in\Lambda$, then $\kappa_x\le0$ and $\mu_\gamma f_{x_1}(z_x)=\ve^{1/2}=F^+_\gamma(0)$; if $x+v\in\Lambda$, then $\varphi(x+v)=\varphi(x)+B_v$, which exceeds $B_v-\theta>0$, so $\kappa_{x+v}\ge1$ and $\mu_\gamma\Phi_{\gamma,(x+v)_1,0}(z_{x+v})=\ve^{-1/2}=F^-_\gamma(0)$ by \eqref{F3}; otherwise both are values of the definition. So the right side is $\frac{\ve}{\ve-1}\sum_{x\in G}\br{x;u}_\gamma F^+_\gamma(x)/F^-_\gamma(x+v)$; and $1-Y\neq0$ since $z_v\notin\Z\tau_0+\Z$.

\emph{Evaluation.} $\Phi_{\gamma,p',0}(y')=\Phi_{\gamma,p,1}(y)=(1-Y)\Phi_{\gamma,p,0}(y)=(1-Y)\mu_\gamma^{-1}F^-_\gamma(v)$, and, by \eqref{A:transl} and \eqref{A:index} with $k=1$ (as $u,u+v\notin\Lambda$), $\Phi_{\gamma,p'+\ell,0}(w+y')=\Phi_{\gamma,u_1+v_1+1,1}(z_{u+v})=\mu_\gamma^{-1}F^+_\gamma(u+v)$ and $\Phi_{\gamma,\ell,1}(w)=\mu_\gamma^{-1}F^-_\gamma(u)$. So $\frac\ve{\ve-1}\sum_x\br{x;u}_\gamma F^+_\gamma(x)/F^-_\gamma(x+v)=\sqrt\ve\,F^+_\gamma(u+v)/(F^-_\gamma(u)F^-_\gamma(v))$, and $(\ve-1)/\sqrt\ve=\sqrt N$.
\end{proof}

To reach the other pairs we use conjugation and a finite Fourier relation. For functions $f$ on $G$ put $\mathcal Ff(u)=N^{-1/2}\sum_{x\in G}\br{x;u}_\gamma f(x)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:A-defect}
\begin{enumerate}[label=(\roman*)]
\item $\br{x;y}_\gamma$ is a symmetric bicharacter of $G$, nondegenerate: $\br{x;y}_\gamma=1$ for all $y$ if and only if $x\in\Lambda$. Also $\br{u+v}_\gamma=\br u_\gamma\br v_\gamma\br{u;v}_\gamma$ and $\br{-u}_\gamma=\br u_\gamma$; so $\mathcal F$ is unitary, with inverse $\mathcal F^{-1}h(x)=N^{-1/2}\sum_u\br{x;u}_\gamma^{-1}h(u)$.
\end{enumerate}
For $u,v\in G$ let $L(u,v)$ and $P(u,v)$ be the left and right sides of \eqref{eq:A-sevenid}, and $\mathcal D=L-P$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\mathcal D(u,0)=0$ for $u\neq0$, and $\mathcal D(0,v)=0$ for $v\neq0$;
\item $\mathcal D(u,v)=\br{u;v}_\gamma^{-1}\br v_\gamma^{-1}\mathcal D(-u-v,v)$; in particular $\mathcal D(u,-u)=0$ for $u\neq0$;
\item $\mathcal D(u,v)=\mathcal D(v,u)$;
\item for $v\neq0$ and $x\in G$, $\mathcal F^{-1}(\mathcal D(\cdot,v))(x)=-\br{x;v}_\gamma F^-_\gamma(v)^{-1}\mathcal D(-x,-v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\br\cdot$ for $\br\cdot_\gamma$ and $F^\pm$ for $F^\pm_\gamma$. (i) With $J_0=\begin{psmallmatrix}0&1\\-1&0\end{psmallmatrix}$, $\omega(a,b)=aJ_0b^{\mathsf T}$ and $(\gamma-I)J_0+J_0(\gamma-I)^{\mathsf T}=(a+d-2)J_0=NJ_0$, so $\omega(u(\gamma-I),v)-\omega(v(\gamma-I),u)=N\omega(u,v)$: symmetry. Next, $\br{x;y}=1$ for all $y$ if and only if $x(\gamma-I)\in N\Z^2$, if and only if $x\in N\Z^2(\gamma-I)^{-1}=\Z^2(\gamma^{-1}-I)=\Lambda$, as $(\gamma^{-1}-I)(\gamma-I)=-NI$. In $\br{u+v}/(\br u\br v)$ the sign is $(-1)^{u_1v_2+u_2v_1}=(-1)^{\omega(u,v)}$ and the exponential part is $e((\omega(u\gamma,v)+\omega(v\gamma,u))/2N)$; since $\omega(v\gamma,u)-\omega(u\gamma,v)=-(N+2)\omega(u,v)$ by the symmetry computation, the product is $e((2\omega(u\gamma,v)-2\omega(u,v))/2N)=\br{u;v}$. Unitarity: $N^{-1}\sum_u\br{x-x';u}=\delta_{x,x'}$.

(a) $F^+(x)/F^-(x)$ is $1$ for $x\neq0$ and $\ve$ for $x=0$, so $\sqrt NL(u,0)=\sum_x\br{x;u}+\ve-1=\ve-1$ for $u\neq0$, while $\sqrt NP(u,0)=\sqrt N\ve^{1/2}=\ve-1$. By \cref{prop:A-seven}, $1/F^-(x+v)=\cj{F^+(-x-v)}$, so by Parseval $\sqrt NL(0,v)=\sum_u\mathcal FF^+(u)\,\cj{\mathcal Fk(u)}$ with $k(x)=F^+(-x-v)$. By \cref{prop:A-six}, $\mathcal FF^+(u)=\mu_\gamma/F^-(u)$ and $\mathcal Fk(u)=\br{v;u}^{-1}\mu_\gamma/F^-(-u)$, whose conjugate is $\br{v;u}\mu_\gamma^{-1}F^+(u)$ (\cref{lem:A-eta}, \cref{prop:A-seven}). So, for $v\neq0$,
\[
\sqrt NL(0,v)=\sum_u\br{v;u}F^+(u)/F^-(u)=\ve-1=\sqrt NP(0,v).
\]

(b) In $L(u,v)$ substitute $x=-x'-v$ and use \cref{cor:A-five} twice,
\[
F^+(-x'-v)=\br{x'+v}^{-1}/F^-(x'+v),\qquad F^-(-x')=\br{x'}^{-1}/F^+(x');
\]
with (i) this gives
\[
L(u,v)=\br{u;v}^{-1}\br v^{-1}L(-u-v,v),\quad\text{and likewise}\quad P(-u-v,v)=\br v\br{u;v}P(u,v).
\] For $v=-u$ use (a).

(c) By \cref{prop:A-six}, $\mu_\gamma/F^-(x+v)=N^{-1/2}\sum_y\br{y;x+v}F^+(y)$, so
\[
L(u,v)=\mu_\gamma^{-1}N^{-1}\sum_{x,y}\br{x;u}\br{y;v}\br{x;y}F^+(x)F^+(y)
\]
is symmetric, and so is $P$.

(d) $L(\cdot,v)=\mathcal Fg_v$ with $g_v(x)=F^+(x)/F^-(x+v)$, so $\mathcal F^{-1}L(\cdot,v)=g_v$. Substituting $u=u'-v$, $\mathcal F^{-1}P(\cdot,v)(x)=\br{x;v}F^-(v)^{-1}L(-x,-v)$. By \cref{cor:A-five} as in (b), $P(-x,-v)=\br{x;v}^{-1}F^-(v)g_v(x)$, as $F^+(v)=F^-(v)$ for $v\neq0$. Hence $\mathcal F^{-1}\mathcal D(\cdot,v)(x)=g_v(x)-\br{x;v}F^-(v)^{-1}L(-x,-v)=-\br{x;v}F^-(v)^{-1}\mathcal D(-x,-v)$.
\end{proof}

\begin{lemma}\label{lem:A-conjgood}
Let $g\in\mathrm{SL}_2(\Z)$ have second row $t=(t_1,t_2)$, let $\gamma'=g\gamma g^{-1}=\begin{psmallmatrix}a'&b'\\c'&d'\end{psmallmatrix}$, and let $\tau_0'$ be the repelling fixed point of $\gamma$. Then $c'=c(t_1\tau_0+t_2)(t_1\tau_0'+t_2)$. If $c'>0$ and $s$ is the sign of $t_1\tau_0+t_2$, then $x\mapsto x'=s\,xg^{-1}$ is an isomorphism $G_\gamma\to G_{\gamma'}$ with $\br{x';y'}_{\gamma'}=\br{x;y}_\gamma$, $F^\pm_{\gamma'}(x')=F^\pm_\gamma(x)$ and $\mu_{\gamma'}=\mu_\gamma$, so that $\mathcal D_{\gamma'}(u',v')=\mathcal D_\gamma(u,v)$; and $\varphi_{\gamma'}(x')/\Delta=s\,\omega(x,t(\gamma-I))/N$.
\end{lemma}

\begin{proof}
The lower left entry of $g\gamma g^{-1}$ is $\omega(t\gamma,t)=-bt_1^2+(a-d)t_1t_2+ct_2^2$, and $\tau_0+\tau_0'=(a-d)/c$, $\tau_0\tau_0'=-b/c$. The values: \cref{lem:A-conjinv,lem:A-eta}, with $j_g(\tau_0)=t_1\tau_0+t_2$. The pairing: $\omega(s\,xg^{-1}\cdot g(\gamma-I)g^{-1},s\,yg^{-1})=\omega(x(\gamma-I),y)$, as $\det g=1$; and $\Lambda'=\Lambda g^{-1}$. By \eqref{F1}, $\varphi_{\gamma'}(x')/\Delta=\omega(x',(c',d'-1))/N$, and $(c',d'-1)=(0,1)(\gamma'-I)=t(\gamma-I)g^{-1}$.
\end{proof}

\begin{lemma}\label{lem:A-reach}
Let $u,v\in G$ with $u,v,u+v\neq0$, and not both $2u=0$ and $2v=0$. Then there is $g\in\mathrm{SL}_2(\Z)$ such that $\gamma'=g\gamma g^{-1}$ has $c'>0$, $s=1$ in \cref{lem:A-conjgood}, and $(ug^{-1},vg^{-1})$ is good for $\gamma'$.
\end{lemma}

\begin{proof}
Put $b(\kappa,x)=\omega(x,\kappa(\gamma-I))/N\in\Q/\Z$ for $\kappa,x\in G$; then $e(-b(\kappa,x))=\br{\kappa;x}_\gamma$, and $b$ is symmetric and nondegenerate by \cref{lem:A-defect}(i). Call $t\in\Z^2$ totally positive if $t_1\tau_0+t_2>0$ and $t_1\tau_0'+t_2>0$. If the second row $t$ of $g$ is totally positive, then $c'>0$, $s=1$ and $\{\varphi_{\gamma'}(xg^{-1})/\Delta\}=\{b(t,x)\}$, by \cref{lem:A-conjgood}. As a primitive $t$ is the second row of some $g\in\mathrm{SL}_2(\Z)$, it suffices to find a class $\kappa\in G$ such that (P1) $\kappa$ contains a primitive totally positive vector, and (P2) $b(\kappa,u),b(\kappa,v)\neq0$ and $\{b(\kappa,u)\}+\{b(\kappa,v)\}<1$.

\emph{Structure of $G$.} By the Smith normal form, $\Z^2$ has a basis $(e_1,e_2)$ with $\Lambda=\Z f_1e_1+\Z f_2e_2$, $f_1\mid f_2$, $f_1f_2=N$, $f_1$ the gcd of the entries of $\gamma-I$. Write $G_r$ for the $r$-primary part of $G$ ($r$ prime); it has rank at most $2$, it is cyclic if and only if $r\nmid f_1$, and $\Lambda\subseteq f_1\Z^2$.

\emph{(P1) holds if and only if $\kappa\notin rG$ for every prime $r\mid f_1$.} If $r\mid f_1$, every representative of a class in $rG$ lies in $r\Z^2$. Conversely, write $\kappa\equiv k_1e_1+k_2e_2$ with $\gcd(k_1,k_2,f_1)=1$; pick $y$ with $k_2'=k_2+f_2y\neq0$ and, by the Chinese remainder theorem, $x$ with $r\nmid k_1+f_1x$ for every prime $r\mid k_2'$ (if $r\mid f_1$ then $r\mid k_2$ forces $r\nmid k_1$; if $r\nmid f_1$ one residue of $x$ is excluded). Then $t_0=(k_1+f_1x)e_1+k_2'e_2$ is primitive and lies in $\kappa$. Since $N\Z^2\subseteq\Lambda$: if $t_0=(p_0,q_0)$ with $p_0\neq0$, then $t=(p_0,q_0+kNp_0)$ is primitive, lies in $\kappa$, and for $k\to\infty$ with $kp_0>0$ is totally positive; if $p_0=0$, first replace $t_0=(0,\pm1)$ by $(\pm N,\pm1)$. Call the set of such classes $\mathrm{Prim}$; $-\mathrm{Prim}=\mathrm{Prim}$.

\emph{(P2) from a class avoiding three kernels.} If $\kappa\in\mathrm{Prim}$ has $b(\kappa,x)\neq0$ for every $x$ in the set $\mathcal S=\{u,v,u+v\}$, then $\{b(\kappa,u)\}+\{b(\kappa,v)\}\neq1$, and $\kappa$ or $-\kappa$ satisfies (P2), as $\{b(-\kappa,x)\}=1-\{b(\kappa,x)\}$. Such a $\kappa$ exists, by the following.

\emph{Sublemma.} Let $W$ be a finite abelian $r$-group of rank at most $2$ with a nondegenerate symmetric pairing $b$, and $X\subseteq W\smallsetminus\{0\}$ with $|X|\le3$. Then there is $\kappa\in W$ with $b(\kappa,x)\neq0$ for all $x\in X$ and, if $W$ is not cyclic, $\kappa\notin rW$, except possibly when $r=2$, $W$ is not cyclic and $|X|=3$. Indeed, for $x\in X$ of order $r^k$ let $x^*=r^{k-1}x$; $b(\kappa,x)=0$ implies $b(\kappa,x^*)=0$, and $(x^*)^\perp$ is a subgroup of index $r$ containing $rW$. If $W$ is cyclic, all $(x^*)^\perp$ equal the unique maximal subgroup; take a generator. Otherwise $W/rW\cong\F_r^2$, the $(x^*)^\perp$ are preimages of lines, and $|X|$ lines and the origin cover $\F_r^2$ only if $|X|\ge r+1$.

\emph{Assignment.} As $b(\kappa,x)=\sum_rb(\kappa_r,x_r)$ with terms of $r$-power order, $b(\kappa,x)\neq0$ once $b(\kappa_r,x_r)\neq0$ for one $r$. At each prime $r$, the number of nonzero elements among $u_r,v_r,(u+v)_r$ is $0$, $2$ or $3$. So either some element of $\mathcal S$ has an odd prime in its support, and then at most one element of $\mathcal S$ is supported only at $2$, or $u,v\in G_2$.

Case 1. Assign to each $x\in \mathcal S$ an odd prime $r(x)$ with $x_{r(x)}\neq0$ if there is one, and $r(x)=2$ otherwise (for at most one $x$). Apply the Sublemma at each $r$ with $X_r=\{x_r:r(x)=r\}$ ($|X_2|\le1$); at primes $r\mid f_1$ with $X_r=\emptyset$ take any $\kappa_r\notin rG_r$; elsewhere $\kappa_r=0$. Then $\kappa=\sum\kappa_r\in\mathrm{Prim}$ and $b(\kappa,x)\neq0$ on $\mathcal S$.

Case 2: $u,v\in G_2$. If $G_2$ is cyclic the Sublemma applies with $|X|=3$. Otherwise one element of $\mathcal S$ has order $2^k\ge4$; as $\mathcal S$ is unchanged up to signs by $(u,v)\mapsto(v,u)$ and $(u,v)\mapsto(u+v,-v)$, we may take it to be $u$. Let $\chi=b(\cdot,u)$ on $G_2$ (image of order $2^k$), $U=\ker(2^{k-1}\chi)$ (index $2$) and $C=G_2\smallsetminus U$. Every $\kappa\in C$ has $\chi(\kappa)\neq0$ and $\kappa\notin2G_2$. Suppose every $\kappa\in C$ has $b(\kappa,v)=0$ or $b(\kappa,u+v)=0$, so $C=C_v\cup C_w$ with $C_v=C\cap v^\perp$, $C_w=C\cap(u+v)^\perp$, each empty or a coset of $v^\perp\cap U$, resp.\ $(u+v)^\perp\cap U$. If $C_v=C$, then $b(\cdot,v)$ vanishes on $C$ and on $C-C=U$, so on $G_2$, and $v=0$; if $C_w=C$, then $u+v=0$; both are excluded. Otherwise $|C|=|U|\le|C_v|+|C_w|$ forces both subgroups to have index $2$ in $U$ and to be equal, say to $Y$, with $C_v,C_w$ the two cosets of $Y$ in $C$. Then $\chi=b(\cdot,u+v)-b(\cdot,v)$ vanishes on $Y$, so $[U:\ker\chi|_U]\le2$; but $\chi(U)$ has order $2^{k-1}$, so $k=2$ and $\ker\chi|_U=Y$. Then $b(\cdot,v)$ and $\chi$ both map $U$ onto $\{0,\frac12\}$ with kernel $Y$, so $b(\cdot,v-u)$ vanishes on $U$, and $v-u\in U^\perp=\{0,2u\}$: $v=u$ (then $C_v=C\cap u^\perp=\emptyset$, a contradiction) or $v=-u$ (excluded). So some $\kappa\in C$ works. In both subcases, complete $\kappa\in G_2$ by components $\kappa_r\notin rG_r$ at the odd primes $r\mid f_1$ and $\kappa_r=0$ at the other odd primes.
\end{proof}

\begin{proof}[Proof of \cref{thm:A-system}]
\Cref{prop:A-six} is \eqref{eq:A-six}. For \eqref{eq:A-sevenid}, $\mathcal D(u,v)=0$ when $v=0$, $u=0$ or $u+v=0$ by \cref{lem:A-defect}(a), (b). If $u,v,u+v\neq0$ and not $2u=2v=0$, \cref{lem:A-reach} gives $g$ for which $(ug^{-1},vg^{-1})$ is good for $\gamma'$, and \cref{prop:A-good} for $\gamma'$ with \cref{lem:A-conjgood} gives $\mathcal D(u,v)=0$.

There remain the pairs with $u,v,u+v\neq0$ and $2u=2v=0$; then $G[2]=\{0,u,v,u+v\}$ is isomorphic to $(\Z/2)^2$. Fix $v\neq0$ with $2v=0$ and let $\{u_0,u_0+v\}=G[2]\smallsetminus\{0,v\}$. By what precedes, $\mathcal D(\cdot,v)$ vanishes off $\{u_0,u_0+v\}$; let $\alpha_0=\mathcal D(u_0,v)$, $\beta_0=\mathcal D(u_0+v,v)$. Apply \cref{lem:A-defect}(d), with $-v=v$ and $\mathcal D(-x,v)=0$ for $x\notin\{u_0,u_0+v\}$: at $x=0$ it gives $\alpha_0+\beta_0=0$, and at $x\notin\{u_0,u_0+v\}$ it gives $N^{-1/2}\br{x;u_0}^{-1}\alpha_0(1-\br{x;v}^{-1})=0$. The character $\br{\cdot;v}$ has order $2$, so it is $-1$ on $N/2$ classes. If $N>4$, one of them lies outside $\{u_0,u_0+v\}$, so $\alpha_0=\beta_0=0$. If $N=4$, then $G=(\Z/2)^2$, $\Lambda=2\Z^2$ and $\gamma=I+2M_0$ with $M_0$ integral, $a,d$ odd and $a+d=6$. Then $\br{v;v}=(-1)^{\omega(vM_0,v)}$ with $\omega(vM_0,v)\equiv(b/2)v_1+(c/2)v_2\pmod2$, the coefficient $(a-d)/2=a-3$ of $v_1v_2$ being even; and $b/2,c/2$ are not both even, since $bc=ad-1=8-(a-3)^2$ is $\equiv8$ or $4\pmod{16}$. So $\br{v;v}=-1$ for exactly two nonzero $v$, say $v=w_1$ and $v=w_2$; for those, $x=v$ gives $\alpha_0=0$, so $\mathcal D(\cdot,w_i)=0$ and, by \cref{lem:A-defect}(c), $\mathcal D(w_i,\cdot)=0$. For the third nonzero class $w_1+w_2$ the remaining pairs are $(w_1,w_1+w_2)$ and $(w_2,w_1+w_2)$, and $\mathcal D(w_i,w_1+w_2)=\mathcal D(w_1+w_2,w_i)=0$.
\end{proof}

\subsection{Units at the primes above 2}

\begin{lemma}[distribution of index two]\label{lem:A-index2}
Let $N$ be even, let $0\neq x\in G$ with $2x=0$, represented by $u^x\in\Z^2$, put $r_x=u^x(\gamma^{-1}-I)^{-1}\in\frac12\Z^2\smallsetminus\Z^2$, and let $V=\begin{psmallmatrix}n&k\\0&m\end{psmallmatrix}$ be the one of $\begin{psmallmatrix}2&0\\0&1\end{psmallmatrix}$, $\begin{psmallmatrix}1&0\\0&2\end{psmallmatrix}$, $\begin{psmallmatrix}2&-1\\0&1\end{psmallmatrix}$ with $\Z^2V^{-1}=\Z^2+\Z r_x$. Then $\gamma_x=V^{-1}\gamma V\in\mathrm{SL}_2(\Z)$ has lower left entry $cn/m>0$, trace $N+2$ and attracting fixed point $\tau_x=(m\tau_0-k)/n$, and for every $u\in\Z^2$
\[
F^+_\gamma(u)\,F^+_\gamma(u+u^x)=\mu_\gamma^2\mu_{\gamma_x}^{-1}F^+_{\gamma_x}(uV).
\]
In particular $F^+_\gamma(u^x)=\mu_\gamma^2/\mu_{\gamma_x}$.
\end{lemma}

\begin{proof}
Let $I=\Z\tau_0+\Z$ and $J=I+\Z z_{u^x}$, so that $J/I=\{0,x\}$ in the coordinates $u\mapsto z_u$ of \cref{sec:A-setting}; in these coordinates $J$ is $\Z^2V^{-1}$, as $z_{u^x}=r_x(\tau_0,1)^{\mathsf T}$. So the rows of $V^{-1}$ give an oriented basis of $J$ with second vector $1/m>0$, its normalized point is $\tau_x$, and $\ve$ acts on it by $\gamma_x$, which is integral as $\ve J=J$ ($x$ is fixed by $\ve$). The matrix $\gamma_x$ has trace $N+2$, lower left entry $cn/m$ and $j_{\gamma_x}(\tau_x)=j_\gamma(\tau_0)=\ve$, so $\tau_x$ is its attracting fixed point. If $(\ve^{-1}-1)y=u_1\tau_0+u_2$, then $(\ve^{-1}-1)y=(uV)V^{-1}(\tau_0,1)^{\mathsf T}$ has coordinates $uV$ in this basis. So the identity is \cite[(11)]{RW2} (\cite[Proposition~3(ii)]{RW2}) for the subgroup $\{0,x\}$, and its proof is that of \cite[Lemma~10]{RW2} and \cite[App.~A]{RW2}, which do not use \cite[Theorems~1 and~11]{RW1}. At $u=0$ it gives the last assertion, as $F^+_\gamma(0)=F^+_{\gamma_x}(0)=\sqrt\ve$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}[{\cite[Theorems~1 and~11]{RW1}}]\label{thm:A-2adic}
Let $N\ge2$, let $\gamma_1,\dots,\gamma_h$, with positive lower left entries, represent the $\mathrm{SL}_2(\Z)$-conjugacy classes of matrices of trace $N+2$, and let $X_N$ be the affine variety over $\Q(\zeta_{24},\zeta_{2N},\sqrt N)$ with coordinates $E_i(w)$, $1\le i\le h$, $w\in G_{\gamma_i}$, defined by the following equations, for each $i$:
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:A2-zero} $E_i(0)^2=\sqrt NE_i(0)+1$;
\item\label{it:A2-inv} $E_i(w)E_i(-w)=\br{w}_{\gamma_i}^{-1}$ for $w\neq0$;
\item\label{it:A2-sys} the last identity of \cref{thm:A-system} with $F^+=E_i$ and $F^-(y)^{-1}$ replaced by $\br{y}_{\gamma_i}E_i(-y)$;
\item\label{it:A2-two} $E_i(w)E_i(w+x)=\mu_{\gamma_i}^2\mu_{\gamma_j}^{-1}E_j(s\,wVg)$ for each $0\neq x\in G_{\gamma_i}$ with $2x=0$ and each $w$, where $V$ and $\gamma_x=V^{-1}\gamma_iV$ are as in \cref{lem:A-index2}, $\gamma_x=g\gamma_jg^{-1}$ with $g$ fixed, and $s$ is the sign of $j_g(\tau_j)$, $\tau_j$ the attracting fixed point of $\gamma_j$.
\end{enumerate}
Then every coordinate of every point of $X_N(\Qb)$ is a unit at every place of $\Qb$ above $2$, and $X_N$ is zero-dimensional. The values $F^+_{\gamma_i}(w)$ form a point of $X_N$; so every $F^\pm_\gamma(u)$, for $\gamma$ of trace $N+2$ with positive lower left entry, is algebraic and is a unit at every place above $2$.
\end{theorem}

\begin{proof}
There are finitely many classes: $\gamma\mapsto(c,d-a,-b)$ is an equivariant bijection onto the binary quadratic forms of discriminant $N(N+4)$, not a square, and every class has a representative with $c>0$. Write $E=E_i$, $\br\cdot=\br\cdot_{\gamma_i}$. Substituting $x\mapsto-x-v$ in the last identity of \cref{thm:A-system} and using $\br{u;v}\br u\br v=\br{u+v}$ gives
\[
\frac1{\sqrt N}\sum_{t\in G}E(t)\br tE(x-t)\br{t;y}=\br{x+y}E(-x-y)E(x)E(y)-NE(0)\delta(x)\delta(y)
\]
\cite[(36)]{RW1} for $(x,y)\neq(0,0)$, and at $(0,0)$ both sides equal $E(0)+\sqrt N$ by \labelcref{it:A2-zero}. At $x=2u$, $y=-u$ with $u\neq0$, using $E(-u)=\br u^{-1}E(u)^{-1}$,
\begin{equation}\label{eq:A-2adic}
\sqrt NE(2u)=E(u)^4+\sum_{s\neq0,\,2s=0}\br sE(u)^2E(u+s)^2+2E(u)^2\sum_{\{s,-s\},\,2s\neq0}\br sE(u+s)E(u-s).
\end{equation}
Let $P\in X_N(\Qb)$, let $v$ be a valuation of $\Qb$ with $v(2)=1$, and let $\mu$ be the least valuation of a coordinate of $P$ (all are nonzero by \labelcref{it:A2-zero} and \labelcref{it:A2-inv}). Suppose $\mu<0$, attained at $E_i(u)$; then $u\neq0$, since $E_i(0)$ is a root of $X^2-\sqrt NX-1$. By \labelcref{it:A2-two} each term of the first sum in \eqref{eq:A-2adic} is a root of unity times $E_j(w')^2$, of valuation at least $2\mu>4\mu$, and the last sum has valuation at least $1+4\mu$. So the right side has valuation $4\mu$, while the left side has valuation at least $\mu$. Hence $4\mu\ge\mu$, that is $\mu\ge0$, contradicting $\mu<0$. So $\mu\ge0$, and \labelcref{it:A2-zero} and \labelcref{it:A2-inv} give valuation $0$ everywhere. For each coordinate, its image of $X_N(\Qb)$ is constructible, hence finite or cofinite; a cofinite subset of $\Qb$ contains some $2^{-k}$, of negative valuation. So $X_N(\Qb)$ is finite and $X_N$ is zero-dimensional. The values $F^+_{\gamma_i}(w)$ satisfy \labelcref{it:A2-zero}--\labelcref{it:A2-sys} by \cref{thm:A-system} and \cref{cor:A-five}, and \labelcref{it:A2-two} by \cref{lem:A-index2} followed by \cref{lem:A-conjinv} and \cref{lem:A-eta}. A zero-dimensional variety of finite type over a number field has all its complex points over $\Qb$. Every $\gamma$ of trace $N+2$ with $c>0$ is conjugate to some $\gamma_i$, and \cref{lem:A-conjinv} identifies its values with coordinates of this point; $F^-$ differs from $F^+$ only at $0$, where $\ve^{-1/2}$ is a unit.
\end{proof}

For even $N$ the proof of \cite[Theorem~11]{RW1} uses \cite[Proposition~9]{RW1} at $2x=0$, which is \cref{lem:A-index2}. For odd $N$ there are no equations \labelcref{it:A2-two}. For $N=1$ the group $G$ is trivial, and the only values $F^\pm_\gamma(0)=((1+\sqrt5)/2)^{\pm1}$ are units.

\subsection{Two remarks of the first paper}
A metric group is a finite abelian group $G$ of order $N$ with a function $\br\cdot$ such that $\br{-x}=\br x$ and $\br{x;y}=\br{x+y}/(\br x\br y)$ is a nondegenerate bicharacter; $\int_Gf=N^{-1/2}\sum_{x\in G}f(x)$ and $\hat f(y)=\int_Gf(x)\br{x;-y}\,dx$. A finite quantum dilogarithm on $G$ is a function $E\colon G\to\C$ with
\begin{equation}\label{eq:A-pentagon}
E(x)E(y)\br{x;y}=C+\int_GE(x-t)E(t)E(y-t)\br t\,dt\qquad(x,y\in G)
\end{equation}
for a constant $C\neq0$ \cite[Definitions~1 and~4]{RW1}. For $N>4$, \cite[Theorem~5]{RW1} shows: (i) $E(0)^2=\sqrt NE(0)+1$ and $C=-\hat E(0)$; (ii) $E(u)E(-u)=\br u^{-1}$ for $u\neq0$; (iii) $\hat E(u)=\lambda\br uE(u)$ with $\lambda=\hat E(0)/E(0)$; (iv) $\tilde E=\br\cdot E$ satisfies the dual relation $\br{x;y}^{-1}\tilde E(x)\tilde E(y)=\tilde C+\int_G\tilde E(y-z)\tilde E(z)\br z^{-1}\tilde E(x-z)\,dz$ with $\tilde C=\lambda^{-2}C$.

\begin{lemma}[{\cite[Remark~3]{RW1}}]\label{lem:A-rem3}
Let $E$ be a finite quantum dilogarithm on a metric group of order $N\in\{2,3,4\}$ with $E(0)^2=\sqrt NE(0)+1$. Then (i)--(iv) hold for $E$.
\end{lemma}

\begin{proof}
Every step of the proof of \cite[Theorem~5]{RW1} holds for $N\ge2$ except the exclusion, in its footnote, of the case in which $\tilde E$ is constant on $G\smallsetminus0$. That proof gives $E(u)E(-u)\br u=\sqrt NE(0)\delta(u)-C/\hat E(0)$; at $u=0$ the imposed relation gives $C=-\hat E(0)$, and then (ii). It gives also that $d=\hat E(u)\hat E(-u)\br u^{-1}$ is constant on $G\smallsetminus0$, so $d=\lambda^2$ with $\lambda$ as in that proof, and that $\lambda^2-\hat E(0)^2=-\sqrt N\hat E(0)\lambda$. So $\sigma=\hat E(0)/\lambda$ satisfies $\sigma^2=\sqrt N\sigma+1$, and $\sigma=E(0)$ or $\sigma=-1/E(0)$; the first is the assertion $\lambda=\hat E(0)/E(0)$, from which (iii) and (iv) follow as in that proof. In the second case the proof's dichotomy forces $\tilde E\equiv k$ on $G\smallsetminus0$, hence by (ii) $\br\cdot\equiv s$ on $G\smallsetminus0$ with $k^2=s$. Then $\hat E(x)=N^{-1/2}(E(0)-k/s)=\lambda k$ for $x\neq0$ and $\hat E(0)=N^{-1/2}(E(0)+(N-1)k/s)$, and $\lambda=-\hat E(0)E(0)$; eliminating with $E(0)^2=\sqrt NE(0)+1$ gives $E(0)(Nk+s\sqrt N)=1-s$. The metric groups of order at most $4$ with $\br\cdot$ constant on $G\smallsetminus0$ are $\Z/2$ ($s=\pm i$), $\Z/3$ ($s$ a primitive cube root of unity) and $(\Z/2)^2$ with $s=-1$; there is none on $\Z/4$, where $\br1^2=\br{1;1}$ is a primitive fourth root of unity, so that $\br2=\br1^4=-1\neq\br1$. In each of these cases, for both $k=\pm\sqrt s$, the number $(1-s)/(Nk+s\sqrt N)$ is not real (its imaginary part is $\pm3\sqrt2/10$ or $\pm\sqrt2/2$ for $\Z/2$, $\pm7\sqrt3/26\pm1/13$ for $\Z/3$, and $\pm2/5$ for $(\Z/2)^2$), while $E(0)$ is a real root of $X^2-\sqrt NX-1$. So the second case does not occur.
\end{proof}

\begin{lemma}[{\cite[Remark~4]{RW1}}]\label{lem:A-rem4}
Let $G$ be a metric group of order $N\ge2$ and let $E\colon G\to\C$ be such that $\tilde E=\br\cdot E$ satisfies the dual relation of (iv) with some $\tilde C\neq0$, and, if $N\le4$, $E(0)^2=\sqrt NE(0)+1$. Then $E$ is a finite quantum dilogarithm on $G$.
\end{lemma}

\begin{proof}
Let $\bar G$ be $G$ with $\br\cdot^{-1}$; it is a metric group, with bicharacter $\br{x;y}^{-1}$. The dual relation for $\tilde E$ is \eqref{eq:A-pentagon} for $\tilde E$ on $\bar G$, with the constant $\tilde C$; and $\tilde E(0)=E(0)$. By \cite[Theorem~5(iv)]{RW1} on $\bar G$ (with \cref{lem:A-rem3} if $N\le4$), the function $\br\cdot^{-1}\tilde E=E$ satisfies the dual relation of $\bar G$, which reads $\br{x;y}E(x)E(y)=C'+\int_GE(y-z)E(z)\br zE(x-z)\,dz$ with $C'\neq0$; this is \eqref{eq:A-pentagon} for $E$ on $G$.
\end{proof}

\cite[Proposition~10]{RW1}, that $F^+_\gamma$ at the attracting fixed point is a finite quantum dilogarithm when $N\ge2$, follows from \cref{thm:A-system} and \cref{cor:A-five} by \cref{lem:A-rem4}.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

@book{Tate84,
  author    = {Tate, John},
  title     = {Les conjectures de {S}tark sur les fonctions {$L$} d'{A}rtin en {$s=0$}},
  series    = {Progress in Mathematics},
  volume    = {47},
  publisher = {Birkh\"auser},
  address   = {Boston, MA},
  year      = {1984},
  note      = {Notes d'un cours \`a Orsay r\'edig\'ees par Dominique Bernardi et Norbert Schappacher}
}

@article{Stark76,
  author  = {Stark, Harold M.},
  title   = {{$L$}-functions at {$s=1$}. {III}. {T}otally real fields and {H}ilbert's twelfth problem},
  journal = {Adv. Math.},
  volume  = {22},
  number  = {1},
  year    = {1976},
  pages   = {64--84},
  note    = {\DOI{10.1016/0001-8708(76)90138-9}}
}

@article{Stark80,
  author  = {Stark, Harold M.},
  title   = {{$L$}-functions at {$s=1$}. {IV}. {F}irst derivatives at {$s=0$}},
  journal = {Adv. Math.},
  volume  = {35},
  number  = {3},
  year    = {1980},
  pages   = {197--235},
  note    = {\DOI{10.1016/0001-8708(80)90049-3}}
}

@misc{RW1,
  author = {Radchenko, Danylo and Wheeler, Campbell},
  title  = {Real quadratic fields and finite quantum dilogarithms {I}},
  year   = {2026},
  note   = {Preprint, \arXiv{2609.21892v2}}
}

@misc{RW2,
  author = {Radchenko, Danylo and Wheeler, Campbell},
  title  = {Stark units for real quadratic fields and reciprocity laws},
  year   = {2026},
  note   = {Hexagon preprint hexagon:2610.00186v1, \url{https://hexagonmath.org/2610.00186v1}}
}

@misc{Kopp25,
  author = {Kopp, Gene S.},
  title  = {The {S}hintani--{F}addeev modular cocycle: {S}tark units from {$q$}-{P}ochhammer ratios},
  year   = {2025},
  note   = {Preprint, \arXiv{2411.06763v3}}
}

@misc{AFK26,
  author = {Appleby, Marcus and Flammia, Steven T. and Kopp, Gene S.},
  title  = {The twisted convolution identity and ghost {$r$}-{SIC}s from finite quantum dilogarithms},
  year   = {2026},
  note   = {Preprint, \arXiv{2609.39192v1}}
}

@misc{AFK25,
  author = {Appleby, Marcus and Flammia, Steven T. and Kopp, Gene S.},
  title  = {A constructive approach to {Z}auner's conjecture via the {S}tark conjectures},
  year   = {2025},
  note   = {Preprint, \arXiv{2501.03970v2}}
}

@article{Rubin96,
  author  = {Rubin, Karl},
  title   = {A {S}tark conjecture ``over {$\mathbf{Z}$}'' for abelian {$L$}-functions with multiple zeros},
  journal = {Ann. Inst. Fourier (Grenoble)},
  volume  = {46},
  number  = {1},
  year    = {1996},
  pages   = {33--62},
  note    = {\DOI{10.5802/aif.1505}}
}

@article{FKV01,
  author  = {Faddeev, Ludvig D. and Kashaev, Rinat M. and Volkov, Alexander Yu.},
  title   = {Strongly coupled quantum discrete {L}iouville theory. {I}. {A}lgebraic approach and duality},
  journal = {Comm. Math. Phys.},
  volume  = {219},
  number  = {1},
  year    = {2001},
  pages   = {199--219},
  note    = {\DOI{10.1007/s002200100412}; equation numbers as in \arXiv{hep-th/0006156v1}}
}

@article{AK14,
  author  = {Andersen, J{\o}rgen Ellegaard and Kashaev, Rinat},
  title   = {A {TQFT} from quantum {T}eichm\"uller theory},
  journal = {Comm. Math. Phys.},
  volume  = {330},
  number  = {3},
  year    = {2014},
  pages   = {887--934},
  note    = {\DOI{10.1007/s00220-014-2073-2}; equation numbers as in \arXiv{1109.6295v2}}
}

@misc{Dasgupta99,
  author = {Dasgupta, Samit},
  title  = {Stark's conjectures},
  year   = {1999},
  note   = {Senior thesis, Harvard University, \url{https://sites.math.duke.edu/~dasgupta/papers/Dasguptaseniorthesis.pdf}}
}

@article{Shintani78,
  author  = {Shintani, Takuro},
  title   = {On certain ray class invariants of real quadratic fields},
  journal = {J. Math. Soc. Japan},
  volume  = {30},
  number  = {1},
  year    = {1978},
  pages   = {139--167},
  note    = {\DOI{10.2969/jmsj/03010139}}
}

@article{Yamamoto08,
  author  = {Yamamoto, Shuji},
  title   = {On {K}ronecker limit formulas for real quadratic fields},
  journal = {J. Number Theory},
  volume  = {128},
  number  = {2},
  year    = {2008},
  pages   = {426--450},
  note    = {\DOI{10.1016/j.jnt.2007.05.010}}
}

@misc{PARI,
  author = {{The PARI~Group}},
  title  = {{PARI/GP}},
  year   = {2025},
  note   = {Univ. Bordeaux, \url{https://pari.math.u-bordeaux.fr/}}
}

@misc{mpmath,
  author = {{The mpmath development team}},
  title  = {mpmath: a {P}ython library for arbitrary-precision floating-point arithmetic},
  year   = {2023},
  note   = {\url{https://mpmath.org/}}
}

@misc{Record,
  author = {Jaswal, Manvir},
  title  = {Programs and data for ``{S}quare roots of {S}tark units over real quadratic fields''},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24912520}}
}

\end{document}